\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=29mm,bottom=29mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true,bookmarksdepth=2]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}

\newcommand{\AAx}{\mathcal A}
\newcommand{\BB}{\mathcal B}
\newcommand{\DD}{\mathcal D}
\newcommand{\EE}{\mathcal E}
\newcommand{\Ex}{\mathbf E_x}
\newcommand{\Px}{\mathbf P_x}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\ph}{\varphi}
\newcommand{\ep}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1\right\rangle_L}
\newcommand{\eqq}{\mathrm e_q}
\newcommand{\room}[1][6]{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\newpage\fi}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 13, 2026}

\title[A two-frequency sieve on shifted primes]{Lower bounds for a two-frequency sieve\\ on shifted primes}
\hypersetup{pdftitle={Lower bounds for a two-frequency sieve on shifted primes}}
\begin{document}
\begin{abstract}
For each odd prime $p$, let $i_p$ be the index of the subgroup generated
by $2$ in the multiplicative group modulo $p$. A proposed large-sieve
bound for the pairs $(p,i_p)$ sums the squared moduli of their
exponential sums over both nonzero frequencies modulo each odd prime
$q\le Q$, with $p\le x$ and $i_p\le\sqrt{x}\log x$. We prove
unconditionally that the ratio of this energy to $(Q^3+x)\pi(x)$ is
$\gg x^{1/8}$ at $Q=x^{1/3}$ and $\gg x^{1/6}$ for some $Q$ between
$x^{1/3}$ and $x^{5/12}$, where $\pi(x)$ counts the primes up to $x$.
The bounds extend to positive divisors of $p-1$ satisfying the same
size restriction outside a set of primes of relative density zero.
Two orthogonal projections detect small index values and divisibility
by intermediate primes. Three moments of the contribution of small
prime factors to $\log(p-1)$ control their combined effect. For the
subgroup generated by $2$ and $3$, we also characterize convergence of
the quarter moment of the index by a mean count of splitting primes,
assuming the generalized Riemann hypothesis for the division fields
of $2$.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}
A proposed large-sieve estimate for Artin's primitive root problem
assigns two independent additive frequencies to a prime and its residual
index. We ask how large the resulting sum of squares must be. The answer
depends on the divisibility of the index by factors of the shifted prime
$p-1$. This leads first to an unconditional counterexample at the
original cutoff and then to a separate question about splitting primes.

\room[9]
\subsection{The proposed estimate}
Throughout, $p$ denotes a prime, $q$ an odd prime, $x\ge3$ a real
parameter and $Q\ge3$ an upper cutoff for $q$. Write $\pi(y)$ for the
number of primes at most $y$ and $\Pi(y)=\pi(2y)-\pi(y)$ for the count
in $(y,2y]$. All logarithms are natural. Write $\FF_\ell$ for the field of residues modulo a prime
$\ell$ and $\FF_\ell^\times$ for its multiplicative group. For an
integer $g$ coprime to $p$, $\ord_p(g)$ is its multiplicative order in
$\FF_p^\times$. Write $\mathrm i$ for the imaginary unit. For odd $p$ set
\[
 i_p=\frac{p-1}{\ord_p(2)},\qquad
 \mathcal P_2(x)=\{p:2<p\le x,\ i_p\le\sqrt{x}\log x\},\qquad
 \eqq(u)=\exp(2\pi\mathrm i u/q).
\]
Here and below a sum indexed by $q$ runs only over odd primes.
For nonnegative $B$, the notations $A=O(B)$ and $A\ll B$ mean
$|A|\le C B$ for a constant independent of the growing parameters.
We write $B\gg A$ for $A\ll B$, $A\asymp B$ for two-sided bounds
between nonnegative quantities, $A\sim B$ for $A/B\to1$, and
$A=o(B)$ for $A/B\to0$. Subscripts indicate dependence of constants.
In their approach to Artin's primitive root conjecture, Murty and Naik
\cite[pp.~2--3]{MN} propose the estimate below in display (3).
We have written out the restriction indicated by the prime on their
inner sum.
\begin{equation}\label{eq:mn}
 \sum_{2<q\le Q}\ \sum_{c,d\in\FF_q^\times}
 \left|\sum_{p\in\mathcal P_2(x)}\eqq(pd-i_pc)\right|^2
 \ll (Q^3+x)\pi(x).
\end{equation}
The outer sum is cumulative. The two frequencies run independently
through the nonzero residues. Terms with $q\mid i_p$ are included.
The cutoff uses $x$ even for small $p$. In the Frobenius
interpretation one omits $p=q$. We prove all the lower bounds with
either choice for that term.

The estimate \eqref{eq:mn} is the hypothesis of \cite[Theorem~1]{MN}.
Our results rule it out even with a loss of any fixed power of $\log x$.
They concern the exponential sums before the passage to characters.
In particular, they leave open the possibility of the analogous bound
for the character sum in \cite[(1)]{MN}. The distinction is visible in
the exact identity in Section~\ref{sec:character}. The implication in
\cite[Theorem~1]{MN} and the primitive root conjecture are logically
separate from the estimate tested here.

\subsection{Results}
The lower bounds use two properties of the residual index that also
hold for many other functions on the primes. We state the theorem for
such functions and then specialize it to the index of $2$.
Let $x$ tend to infinity through real values. Let $\AAx$ be a
set of odd primes up to $x$, let $n=\#\AAx$, and let $f$ assign a
positive integer to each $p\in\AAx$. Both $\AAx$ and $f$ may depend
on $x$. Our general assumptions are
\begin{equation}\label{eq:hyp}
 n\sim\pi(x),\qquad f(p)\mid p-1,\qquad
 \#\{p\in\AAx:f(p)>\sqrt x\log x\}=o(\pi(x)).
\end{equation}
For each $x,q$ fix $\AAx_q=\AAx$ or $\AAx\setminus\{q\}$ independently
of $Q$. For $c,d\in\FF_q^\times$ and $0\le Z<Q$ define
\begin{align}
 S_q(c,d)&=\sum_{p\in\AAx_q}\eqq(pd-cf(p)),&
 E_q&=\sum_{c,d\in\FF_q^\times}|S_q(c,d)|^2,\label{eq:energy}\\
 \EE(x;Z,Q)&=\sum_{Z<q\le Q}E_q,&
 R(x;Z,Q)&=\frac{\EE(x;Z,Q)}{(Q^3+x)\pi(x)}.\label{eq:ratio}
\end{align}
Write $R(x,Q)=R(x;0,Q)$. For $f(p)=i_p$ on $\mathcal P_2(x)$,
\eqref{eq:mn} reads $R(x,Q)\ll1$.

\room
\begin{theorem}\label{th:main}
Under \eqref{eq:hyp}, for all sufficiently large $x$,
\begin{align}
 R(x;x^{1/8},x^{1/3})&\gg x^{1/8},\label{eq:one}\\
 \sup_{x^{1/3}\le Q\le x^{5/12}}R(x;x^{1/6},Q)&\gg x^{1/6}.
 \label{eq:two}
\end{align}
The implied constants are absolute. The threshold may depend on the
rates in \eqref{eq:hyp}. Both assertions also hold with $Z=0$.
\end{theorem}

\begin{cor}\label{cor:actual}
Theorem~\ref{th:main} holds unconditionally for $\AAx=\mathcal P_2(x)$
and $f(p)=i_p$. In particular \eqref{eq:mn} fails at $Q=x^{1/3}$.
\end{cor}
The verification of the size condition for the actual index and the
proof of the corollary appear in Section~\ref{sec:base-two}.

\room[11]
For $p>3$ put $h_p=|\langle 2,3\rangle|$,
where the brackets denote the subgroup generated by the two residue
classes in $\FF_p^\times$, and put $I_p=(p-1)/h_p$.
\begin{theorem}\label{th:rank}
Suppose that \eqref{eq:hyp} holds with the stronger size condition
\begin{equation}\label{eq:smaller}
 \#\{p\in\AAx:f(p)>x^{2/5}\}=o(\pi(x)).
\end{equation}
Then $R(x;x^{21/100},x^{2/5})\gg x^{1/100}$. This applies
unconditionally to $f(p)=I_p$ on the primes $3<p\le x$, with or
without the cutoff $I_p\le\sqrt{x}\log x$.
\end{theorem}

\subsection{How the bounds arise}
Averaging $S_q$ over $d\ne0$ detects repeated residues of $f(p)$.
At $Q=x^{1/3}$ this alone gives
\[
 R(x;Q/2,Q)\gg x^{31/3000}/(\log x)^2
\]
by the large prime factor theorem of Baker and Harman in the form
recorded by Kurlberg and Pomerance \cite[Lemma~19]{KP}.
Section~\ref{sec:short} proves this block estimate and deduces the failure of
\eqref{eq:mn}. The whole block lies inside
$(x^{0.26},x^{1/2-\delta}]$ for fixed $0<\delta<1/6$ and large $x$.
This is the range in which \cite[Section~3.1]{MN} uses partial
summation with a cumulative estimate.

The larger powers in Theorem~\ref{th:main} use a second, orthogonal
projection. It detects the pairs of congruences $p\equiv1$ and
$f(p)\equiv0\pmod q$. We control how often one of the two projections
must be large by estimating the contribution of small factors to
$p-1$. Sections~\ref{sec:moments} and~\ref{sec:bounds} carry out this
argument using only classical estimates for primes in progressions.
Section~\ref{sec:collisions} recovers equal-index pairs from the first
projection. Sections~\ref{sec:splitting} and~\ref{sec:endpoint} relate
the second projection to a mean over splitting primes and to the
moment of order $1/4$ of $I_p$.

For comparison, the upper bound proved in \cite[Theorem~3]{MN} is
$(Q+\sqrt{x}\log x)(Q^2+x)\pi(x)$ up to an absolute factor. At
$Q=x^{1/3}$ the ratio of this scale to the proposed one is
\[
 \frac{(x^{1/3}+\sqrt x\log x)(x^{2/3}+x)}{2x}
 =\frac12(x^{1/3}+\sqrt x\log x)(1+x^{-1/3})
 \sim \frac12\sqrt x\log x.
\]
This larger upper bound accommodates the lower bounds above.

\section{Two orthogonal projections}\label{sec:projections}

The first projection retains the mean in each row of the Fourier array.
The second tests a congruence in the prime variable after removing its
row mean. Their orthogonality allows the two lower bounds to be used
at the same prime modulus.

Use the prime sets and arrays from \eqref{eq:energy}, with $f(p)$ a
positive divisor of $p-1$. Equip these arrays with the inner product $\langle U,V\rangle=\sum_{c,d\ne0}
U(c,d)\overline{V(c,d)}$ on complex arrays indexed by
$(\FF_q^\times)^2$. Thus $E_q=\|S_q\|^2$. We use $\ind$ for an
indicator. Set
\[
 n_q=\#\AAx_q,\quad \ep_q=\ind_{\{q\in\AAx_q\}},\quad
 m_q(s)=\#\{p\in\AAx_q:f(p)\equiv s\pmod q\}\quad(s\in\FF_q).
\]
If $\ep_q=0$, put $b_q(s)=m_q(s)$. If $\ep_q=1$, put
$b_q(s)=m_q(s)-q\ind_{\{s\equiv f(q)\bmod q\}}$. This convention
never requires evaluating $f$ outside its domain.

\subsection{The row means}
When many values of $f(p)$ fall into the same residues, averaging in
the prime frequency $d$ retains part of their contribution. We first
compute the squared norm of this average, keeping the exceptional
residue $p=q$ in the calculation.
Let $\BB_q$ be the squared norm of the orthogonal projection of $S_q$
onto arrays constant in $d$ for each $c$.
\begin{prop}\label{prop:row}
We have
\begin{equation}\label{eq:row}
 \BB_q=\frac{q\sum_{s\in\FF_q} b_q(s)^2-(n_q-q\ep_q)^2}{q-1}.
\end{equation}
If at least $A\ge q$ of the values $f(p)$ for $p\in\AAx_q$, counted
with multiplicity, lie
in a set of $M\ge1$ residues modulo $q$, then
\begin{equation}\label{eq:concentration}
 E_q\ge\BB_q\ge
 \frac{q(A-q)^2}{(q-1)M}-\frac{(n_q+q)^2}{q-1}.
\end{equation}
\end{prop}
\begin{proof}
For an integer $u$, put $z=\eqq(u)$. Since $z^q=1$, summing first
over all residues gives
\[
 \sum_{d\in\FF_q}\eqq(ud)=\sum_{j=0}^{q-1}z^j
 =\begin{cases}
    q,& q\mid u,\\[2pt]
    (1-z^q)/(1-z)=0,& q\nmid u.
   \end{cases}
\]
The term $d=0$ equals one in both cases. Hence
\begin{equation}\label{eq:orth}
 \sum_{d\in\FF_q^\times}\eqq(ud)=q\ind_{\{q\mid u\}}-1 .
\end{equation}

\smallskip\noindent\emph{The projection and the prime $p=q$.}
For each $c\ne0$ set $M_q(c)=(q-1)^{-1}\sum_{d\ne0} S_q(c,d)$ and
let $\mathbf S_q^{\rm row}(c,d)=M_q(c)$. If an array $V$ has entries $V(c,d)=v(c)$,
then
\[
 \langle S_q-\mathbf S_q^{\rm row},V\rangle
 =\sum_{c\ne0}\overline{v(c)}
 \left(\sum_{d\ne0}S_q(c,d)-(q-1)M_q(c)\right)=0.
\]
Thus $\mathbf S_q^{\rm row}$ is the orthogonal projection and
$E_q=\|\mathbf S_q^{\rm row}\|^2+\|S_q-\mathbf S_q^{\rm row}\|^2\ge\BB_q$.
Using \eqref{eq:orth} in the $d$-sum gives
\begin{align*}
 (q-1)M_q(c)
 &=\sum_{p\in\AAx_q}\eqq(-cf(p))\sum_{d\ne0}\eqq(pd)\\
 &=\sum_{p\in\AAx_q}\eqq(-cf(p))\big(q\ind_{\{p=q\}}-1\big)\\
 &=-\sum_{s\in\FF_q}m_q(s)\eqq(-cs)
       +q\!\!\sum_{\substack{p\in\AAx_q\\p=q}}\!\!\eqq(-cf(p))
 =-\sum_{s\in\FF_q}b_q(s)\eqq(-cs).
\end{align*}
The restricted sum in the last line is empty if $\ep_q=0$ and consists
of one term otherwise. Thus $\sum_s b_q(s)=\sum_s m_q(s)-q\ep_q
=n_q-q\ep_q$.

\smallskip\noindent\emph{The squared norm.}
Each row contributes $q-1$ identical squared moduli. Since the
$b_q(s)$ are real, expanding the product with its conjugate gives
\begin{align*}
 (q-1)\BB_q
 &=(q-1)^2\sum_{c\ne0}|M_q(c)|^2\\
 &=\sum_{s,t\in\FF_q}b_q(s)b_q(t)
            \sum_{c\ne0}\eqq(c(t-s))\\
 &=\sum_{s,t\in\FF_q}b_q(s)b_q(t)
            \big(q\ind_{\{s=t\}}-1\big)\\
 &=q\sum_{s\in\FF_q}b_q(s)^2-
                 \left(\sum_{s\in\FF_q}b_q(s)\right)^2.
\end{align*}
Substitution of the total mass proves \eqref{eq:row}.

\smallskip\noindent\emph{Concentration on a set of residues.}
Let $J\subseteq\FF_q$ have size $M$ as in the hypothesis. Although
one corrected count may be negative, its effect on the sum over $J$
is at most $q$. In particular,
\[
 \sum_{s\in J}b_q(s)
 =\sum_{s\in J}m_q(s)
  -q\!\!\sum_{\substack{p\in\AAx_q\\p=q}}\!\!\ind_{\{f(p)\bmod q\in J\}}
 \ \ge\ A-q\ \ge\ 0 .
\]
We can therefore square the lower bound before applying Cauchy--Schwarz. We obtain
\[
 (A-q)^2\le\Big(\sum_{s\in J} b_q(s)\Big)^2
 \le M\sum_{s\in J}b_q(s)^2\le M\sum_{s\in\FF_q}b_q(s)^2.
\]
Together with $|n_q-q\ep_q|\le n_q+q$, formula \eqref{eq:row} gives
\[
 E_q\ge\BB_q
 \ge\frac{1}{q-1}\left(\frac{q(A-q)^2}{M}-(n_q+q)^2\right),
\]
which is \eqref{eq:concentration}.
\end{proof}

A small integer value occupies one of only $\lfloor x^b\rfloor$ residue
classes. The next estimate sums the resulting concentration over moduli
for which that number is small compared with $q$.

\begin{lemma}\label{lem:small}
Let $0<b<v<1$ and $\eta>0$ be fixed. If at least $\eta\pi(x)$
primes of $\AAx$ have $f(p)\le x^b$, then for large $x$
\begin{equation}\label{eq:small}
 \sum_{x^v/2<q\le x^v}\BB_q
 \gg_{b,v,\eta}\frac{\pi(x)^2 x^{v-b}}{\log x}.
\end{equation}
\end{lemma}
\begin{proof}
For $x^v/2<q\le x^v$ set $M=\lfloor x^b\rfloor$ and
$A=\eta\pi(x)-1$. The hypothesis and $\#(\AAx\setminus\AAx_q)\le1$ give
\[
 \#\{p\in\AAx_q:f(p)\le M\}
 \ge \#\{p\in\AAx:f(p)\le x^b\}-1\ge A.
\]
The two inequalities on the exponents give the uniform estimates
\[
 \frac{M}{q}\le 2x^{b-v}\longrightarrow0,\qquad
 \frac{q+1}{\pi(x)}\le\frac{x^v+1}{\pi(x)}
 \sim x^{v-1}\log x\longrightarrow0.
\]
Consequently $1,\ldots,M$ occupy exactly $M$ distinct residues,
$A-q\ge\eta\pi(x)/2$, and $q\le\pi(x)$ for large $x$.

Apply Proposition~\ref{prop:row} with these $M$ residues. Since
$n_q\le\pi(x)$ and $q-1\ge q/2$, the two terms in
\eqref{eq:concentration} satisfy
\begin{align*}
 \frac{q(A-q)^2}{(q-1)M}
 &\ge \frac{\eta^2}{4}\frac{\pi(x)^2}{x^b},\\
 \frac{(n_q+q)^2}{q-1}
 &\le \frac{8\pi(x)^2}{q}
 \le 16x^{b-v}\frac{\pi(x)^2}{x^b}.
\end{align*}
Take $x$ large enough that $16x^{b-v}\le\eta^2/8$. We have proved
a uniform lower bound throughout the block, namely
\[
 \BB_q\ge\frac{\eta^2}{8}\,\frac{\pi(x)^2}{x^b}.
\]
By the prime number theorem and $\log(x^v/2)=v\log x-\log2$,
\begin{align*}
 \pi(x^v)-\pi(x^v/2)
 &=\frac{x^v}{v\log x}
       -\frac{x^v}{2(v\log x-\log2)}
        +o\!\left(\frac{x^v}{\log x}\right)\\
 &=\left(\frac{1}{2v}+o(1)\right)\frac{x^v}{\log x}.
\end{align*}
For large $x$ this count is at least $x^v/(4v\log x)$ and every
prime in the interval is odd. Thus
\[
 \sum_{x^v/2<q\le x^v}\BB_q
 \ge \frac{\eta^2}{8}\frac{\pi(x)^2}{x^b}
           \frac{x^v}{4v\log x}
 =\frac{\eta^2}{32v}\frac{\pi(x)^2x^{v-b}}{\log x}.
 \qedhere
\]
\end{proof}

\subsection{A lower bound on the last dyadic block}\label{sec:short}
A sufficiently large prime factor of $p-1$ forces every admissible
$f(p)$ to be small. This observation and the row mean alone already
test the proposed upper bound in a single dyadic interval.
\begin{prop}\label{prop:short}
Assume \eqref{eq:hyp}. At $Q=x^{1/3}$ one has
\[
 R(x;Q/2,Q)\gg \frac{x^{31/3000}}{(\log x)^2}.
\]
\end{prop}
\begin{proof}
\emph{Counting the primes that survive the cutoff.}
Define
\[
 \mathcal L(x)=
 \{p\le x:\text{some prime }r\mid p-1\text{ satisfies }r>p^{677/1000}\}.
\]
The large prime factor estimate of Baker and Harman \cite[(7.1)]{BH},
in the form of Kurlberg and Pomerance \cite[Lemma~19]{KP}, gives a
constant $\rho>0$ such that
\[
 \#\mathcal L(x)\ge\rho\,\pi(x)
 \qquad\text{for all sufficiently large }x.
\]
Section~\ref{sec:large-factor} gives the passage from the weighted
estimate to this positive proportion. To apply the result to our
choice of divisors, put
\[
 \mathcal Z(x)=\{p\in\AAx:f(p)>\sqrt x\log x\},\qquad
 \mathcal G(x)=\{p\in\mathcal L(x)\cap\AAx:p>x^{9/10}\}
                 \setminus\mathcal Z(x).
\]
Any prime of $\mathcal L(x)$ missing from $\mathcal G(x)$ lies in
at least one of the three exceptional sets. Hence
\begin{align*}
 \#\mathcal G(x)
 &\ge\#\mathcal L(x)-\pi(x^{9/10})-(\pi(x)-n)-\#\mathcal Z(x),\\
 \frac{\#\mathcal G(x)}{\pi(x)}
 &\ge\rho-\frac{\pi(x^{9/10})}{\pi(x)}
              -\left(1-\frac n{\pi(x)}\right)
              -\frac{\#\mathcal Z(x)}{\pi(x)} .
\end{align*}
The last two losses tend to zero by \eqref{eq:hyp}. For the first,
the prime number theorem gives
\[
 \frac{\pi(x^{9/10})}{\pi(x)}
 =(1+o(1))\frac{x^{9/10}}{(9/10)\log x}
                         \frac{\log x}{x}
 =\left(\frac{10}{9}+o(1)\right)x^{-1/10}.
\]
Thus $\#\mathcal G(x)\ge\eta\pi(x)$ for $\eta=\rho/2$ and all
sufficiently large $x$.

\smallskip\noindent\emph{Removing the large factor from $p-1$.}
For $p\in\mathcal G(x)$ choose a prime $r$ as in the definition of
$\mathcal L(x)$. The lower cutoff on $p$ gives
\[
 r>p^{677/1000}>(x^{9/10})^{677/1000}=x^{6093/10000},
 \qquad
 \frac{x^{6093/10000}}{\sqrt x\log x}
 =\frac{x^{1093/10000}}{\log x}\longrightarrow\infty.
\]
It follows uniformly on $\mathcal G(x)$ that $r>\sqrt x\log x\ge f(p)$.
As $r$ is prime and $f(p)\ge1$, we have $\gcd(r,f(p))=1$.
Write $p-1=f(p)k_p$ with $k_p$ a positive integer. Euclid's lemma gives
\[
 r\mid f(p)k_p,\quad \gcd(r,f(p))=1
 \quad\Longrightarrow\quad r\mid k_p
 \quad\Longrightarrow\quad k_p\ge r .
\]
Using the bound on $r$ in terms of $p$ once again, we obtain
\[
 f(p)=\frac{p-1}{k_p}\le\frac{p-1}{r}
       <\frac{p}{p^{677/1000}}
       =p^{323/1000}\le x^{323/1000}.
\]
The bound in terms of $x$ was used to exclude $r\mid f(p)$, while
the bound in terms of $p$ gives the exponent $323/1000$.

\smallskip\noindent\emph{The block sum and the normalization.}
We have shown that
\[
 \#\{p\in\AAx:f(p)\le x^{323/1000}\}
 \ge\#\mathcal G(x)\ge\eta\pi(x).
\]
Take $b=323/1000$ and $v=1/3$ in Lemma~\ref{lem:small}. Its strict
inequality $b<v$ holds since
\[
 v-b=\frac13-\frac{323}{1000}
     =\frac{1000-969}{3000}=\frac{31}{3000}>0.
\]
In particular $x^b/(Q/2)=2x^{-31/3000}\to0$. The proof of
Lemma~\ref{lem:small} gives $\BB_q\ge\eta^2\pi(x)^2/(8x^b)$
at each of at least $x^v/(4v\log x)$ prime levels. Thus
\begin{align*}
 \EE(x;Q/2,Q)
 &=\sum_{Q/2<q\le Q} E_q
 \ge\sum_{Q/2<q\le Q}\BB_q\\
 &\ge \frac{x^v}{4v\log x}\,\frac{\eta^2\pi(x)^2}{8x^b}
 =\frac{\eta^2}{32v}\frac{\pi(x)^2 x^{31/3000}}{\log x}.
\end{align*}
Since $Q^3=x$, the denominator in \eqref{eq:ratio} is $2x\pi(x)$.
Using $\pi(x)\ge x/(2\log x)$ for all sufficiently large $x$, we get
\begin{align*}
 R(x;Q/2,Q)
 &\ge \frac{\eta^2}{64v}\frac{\pi(x)}{x}
                  \frac{x^{31/3000}}{\log x}\\
 &\ge \frac{\eta^2}{128v}\frac{x^{31/3000}}{(\log x)^2}.
\end{align*}
The constant is positive and independent of $x$, as claimed.
\end{proof}
The contradiction with the cumulative estimate follows from positivity.
For each fixed $A\ge0$, the same normalization in both ratios gives
\[
 \frac{R(x,Q)}{(\log x)^A}
 \ge \frac{R(x;Q/2,Q)}{(\log x)^A}
 \gg \frac{x^{31/3000}}{(\log x)^{A+2}}\longrightarrow\infty.
\]
Corollary~\ref{cor:actual}, proved in Section~\ref{sec:base-two},
verifies the hypotheses for the original cutoff. The proofs of
Theorems~\ref{th:main} and~\ref{th:rank} below use a different argument
that also captures prime divisors of intermediate size.

\subsection{The divisibility projection}
The row means do not distinguish primes in the residue class $1$
from other nonzero prime residues. The implication $q\mid f(p)
\Rightarrow p\equiv1\pmod q$ provides a second direction in the array.
Put
\[
 P_q=\#\{p\in\AAx_q:q\mid p-1\},\qquad
 N_q=\#\{p\in\AAx_q:q\mid f(p)\}.
\]
Since $f(p)\mid p-1$, we have $N_q\le P_q$, and neither count is
affected by deleting $q$. Define
\begin{equation}\label{eq:scalar}
 Y_q=\frac{q(q-2)}{q-1}N_q-P_q+\frac{n_q-\ep_q}{q-1},
 \qquad \DD_q=\frac{q}{q-2}|Y_q|^2.
\end{equation}

\begin{prop}\label{prop:second}
Let $\mathbf v_q(c,d)=\eqq(d)+1/(q-1)$. The squared norm of the projection
of $S_q$ onto the line spanned by $\mathbf v_q$ is $\DD_q$. In particular
\begin{equation}\label{eq:both}
 E_q\ge\BB_q+\DD_q .
\end{equation}
\end{prop}
\begin{proof}
\emph{Orthogonality and normalization.}
For each $c\ne0$, formula \eqref{eq:orth} gives
\[
 \sum_{d\ne0}\mathbf v_q(c,d)
 =\sum_{d\ne0}\eqq(d)+\frac{q-1}{q-1}=-1+1=0.
\]
Thus $\langle\mathbf v_q,V\rangle=0$ for every $V(c,d)=v(c)$.
The squared norm of one row is
\begin{align*}
 \sum_{d\ne0}\left|\eqq(d)+\frac1{q-1}\right|^2
 &=\sum_{d\ne0}\left(1+\frac{2\Re\,\eqq(d)}{q-1}
                         +\frac1{(q-1)^2}\right)\\
 &=(q-1)-\frac{2}{q-1}+\frac1{q-1}
 =(q-1)-\frac1{q-1}.
\end{align*}
Summing over $c$ gives $\|\mathbf v_q\|^2=(q-1)^2-1=q(q-2)>0$,
where we use the restriction to odd primes.

\smallskip\noindent\emph{Evaluation of the inner product.}
For $p\in\AAx_q$ abbreviate the two indicators by
$u_{p,q}=\ind_{\{q\mid f(p)\}}$ and $w_{p,q}=\ind_{\{q\mid p-1\}}$.
Since $f(p)\mid p-1$, they satisfy $u_{p,q}w_{p,q}=u_{p,q}$. Using
$\overline{\eqq(d)}=\eqq(-d)$, separate the two frequencies to obtain
\begin{align*}
 \langle S_q,\mathbf v_q\rangle
 &=\sum_{p\in\AAx_q}
  \left(\sum_{c\ne0}\eqq(-cf(p))\right)
  \left(\sum_{d\ne0}\eqq((p-1)d)
           +\frac1{q-1}\sum_{d\ne0}\eqq(pd)\right)\\
 &=\sum_{p\in\AAx_q}(qu_{p,q}-1)
       \left(qw_{p,q}-1+\frac{q\ind_{\{p=q\}}-1}{q-1}\right).
\end{align*}
For $p=q$ the second factor is $-1+(q-1)/(q-1)=0$.
For $p\ne q$ it equals $qw_{p,q}-1-1/(q-1)=q(w_{p,q}-1/(q-1))$.
Put $\AAx'_q=\AAx_q\setminus\{q\}$. The counts on this set are
\[
 \#\AAx'_q=n_q-\ep_q,\qquad
 \sum_{p\in\AAx'_q}u_{p,q}=N_q,\qquad
 \sum_{p\in\AAx'_q}w_{p,q}=P_q ,
\]
since $q$ cannot divide $q-1$ or a positive divisor of $q-1$.
Consequently
\begin{align*}
 \frac{\langle S_q,\mathbf v_q\rangle}{q}
 &=\sum_{p\in\AAx'_q}\left(qu_{p,q}w_{p,q}-w_{p,q}-\frac{qu_{p,q}-1}{q-1}\right)\\
 &=qN_q-P_q-\frac{qN_q-(n_q-\ep_q)}{q-1}\\
 &=\frac{q(q-2)}{q-1}N_q-P_q+\frac{n_q-\ep_q}{q-1}=Y_q.
\end{align*}

\smallskip\noindent\emph{Adding the two energies.}
The projection onto the line spanned by $\mathbf v_q$ is
\[
 \mathbf S_q^{\rm div}=\frac{\langle S_q,\mathbf v_q\rangle}
                     {\|\mathbf v_q\|^2}\mathbf v_q
             =\frac{Y_q}{q-2}\mathbf v_q,\qquad
 \|\mathbf S_q^{\rm div}\|^2=\frac{q(q-2)|Y_q|^2}{(q-2)^2}=\DD_q.
\]
The array $\mathbf S_q^{\rm row}$ from Proposition~\ref{prop:row} is orthogonal
to $\mathbf S_q^{\rm div}$. The remainder $S_q-\mathbf S_q^{\rm row}-\mathbf S_q^{\rm div}$
is orthogonal to both, by the defining property of the projections.
The Pythagorean identity now gives
\[
 E_q=\BB_q+\DD_q+\|S_q-\mathbf S_q^{\rm row}-\mathbf S_q^{\rm div}\|^2
 \ge\BB_q+\DD_q.\qedhere
\]
\end{proof}

\subsection{The nonlinear character sum}\label{sec:character}
Murty and Naik pass from a Frobenius character to additive
frequencies. To identify the part of the energy measured by that
character, take $\AAx=\mathcal P_2(x)$ and $f(p)=i_p$. For every
positive integer $m$ put $\zeta_m=\exp(2\pi\mathrm i/m)$ and
$K_m=\QQ(\zeta_m,2^{1/m})$, taking the positive real radical. For
$p\ne q$ in $\AAx$, let $\chi_q(p)$ be the value at Frobenius of the
unique nonlinear irreducible character of $\operatorname{Gal}(K_q/\QQ)$,
and put
$F_q=\sum_{p\in\AAx\setminus\{q\}}\chi_q(p)$.

\begin{prop}\label{prop:char}
With either convention for $\AAx_q$, one has
\begin{equation}\label{eq:character}
 F_q=qN_q-P_q,\qquad
 Y_q=\frac{q-2}{q-1}F_q+\frac{n_q-\ep_q-P_q}{q-1}.
\end{equation}
In particular, for every $Q\ge3$,
\[
 \sum_{2<q\le Q}|F_q|^2\ll n^2+\sum_{2<q\le Q}\DD_q,\qquad
 \sum_{2<q\le Q}\DD_q\ll n^2+\sum_{2<q\le Q}|F_q|^2 .
\]
\end{prop}
\begin{proof}
We first recover the character value directly from its action on
roots. Put $\theta=2^{1/q}$. The polynomial $T^q-2$ is Eisenstein at
$2$, and the cyclotomic polynomial of prime level $q$ has degree $q-1$.
The two subfields of $K_q$ therefore give
\[
 q=[\QQ(\theta):\QQ]\mid[K_q:\QQ],\qquad
 q-1=[\QQ(\zeta_q):\QQ]\mid[K_q:\QQ].
\]
As the two divisors are coprime, their product divides the degree.
Conversely, $\theta$ is a root of a polynomial of degree $q$ over
$\QQ(\zeta_q)$, so
\[
 [K_q:\QQ]=[K_q:\QQ(\zeta_q)](q-1)\le q(q-1).
\]
Thus equality holds. The field $K_q$ is the splitting field of
$T^q-2$ with roots $\theta_j=\zeta_q^j\theta$, $j\in\FF_q$.
For an automorphism $\sigma$ over $\QQ$ we have
\[
 \sigma(\zeta_q)=\zeta_q^a,\qquad
 \sigma(\theta)=\zeta_q^b\theta,\qquad
 \sigma(\theta_j)=\zeta_q^{aj+b}\theta=\theta_{aj+b}
\]
for some $a\in\FF_q^\times$ and $b\in\FF_q$. The pair $(a,b)$ determines
$\sigma$ on the two field generators. Since the number of possible pairs
is $q(q-1)=[K_q:\QQ]$, every affine map $j\mapsto aj+b$ occurs once.

\smallskip\noindent\emph{Identifying the nonlinear character.}

Let $G=\operatorname{Gal}(K_q/\QQ)$. For class functions $u,v$ use
the character inner product
$\langle u,v\rangle_G=|G|^{-1}\sum_{\sigma\in G}u(\sigma)\overline{v(\sigma)}$.
The permutation character $\tau$ of this action counts fixed roots.
A root is fixed precisely when $(1-a)j=b$. Thus
\[
 \tau(\sigma)=
 \begin{cases}
 q,& a=1,\ b=0,\\
 0,& a=1,\ b\ne0,\\
 1,& a\ne1 .
 \end{cases}
\]
The three cases occur $1$, $q-1$ and $q(q-2)$ times, respectively.
With $1$ denoting the trivial character, we obtain
\[
 \langle\tau,1\rangle_G=\frac{q+q(q-2)}{q(q-1)}=1,\qquad
 \langle\tau,\tau\rangle_G=\frac{q^2+q(q-2)}{q(q-1)}=2 .
\]
The constant functions on the roots supply a copy of the trivial
representation. Its complement has character $\tau-1$ with
\[
 \langle\tau-1,\tau-1\rangle_G=2-2\cdot1+1=1.
\]
By character orthogonality this is the sum of squares of its
irreducible multiplicities, so the complement is irreducible.
Its degree is $q-1>1$. The homomorphism $\sigma\mapsto a$ onto
$\FF_q^\times$ gives $q-1$ distinct linear characters by composition.
Together these have sum of squared degrees
$(q-1)^2+(q-1)\cdot1^2=q(q-1)=|G|$, exhausting the irreducible
characters of $G$.

\smallskip\noindent\emph{Evaluation at a prime.}
For $p\in\AAx\setminus\{q\}$ we have $p\nmid 2q$. The polynomial
$T^q-2$ has no common root modulo $p$ with its derivative $qT^{q-1}$.
Fix a prime ideal of $K_q$ above $p$. The integral roots therefore
have distinct reductions. Inertia fixes those reductions and hence all
roots, proving that $p$ is unramified. Frobenius acts on the reductions
by $u\mapsto u^p$. A reduction is fixed precisely when it belongs to
$\FF_p$. As $\tau$ is constant on conjugacy classes, the count is
independent of the chosen prime ideal and
\[
 \chi_q(p)=\#\{u\in\FF_p^\times:u^q=2\}-1 .
\]
Put $g=\gcd(q,p-1)$. In the cyclic group $\FF_p^\times$ of order
$p-1$, the map $u\mapsto u^q$ has kernel of size $g$ and image of size
$(p-1)/g$. Indeed, for a generator $a_p$, the kernel consists of
the powers $a_p^j$ with $(p-1)\mid qj$, equivalently $((p-1)/g)\mid j$.
Every nonempty fibre is a coset of the kernel. The unique subgroup
of order $(p-1)/g$ contains $2$ exactly when
\[
 \ord_p(2)\mid\frac{p-1}{g}
 \quad\Longleftrightarrow\quad
 g\mid\frac{p-1}{\ord_p(2)}=i_p .
\]
If $q\nmid p-1$ then $g=1$ and there is one solution. If $q\mid p-1$
then $g=q$ and there are $q$ solutions when $q\mid i_p$, zero otherwise.
Subtracting one yields
\[
 \chi_q(p)=
 \begin{cases}
 0,&q\nmid p-1,\\
 -1,&q\mid p-1,\ q\nmid i_p,\\
 q-1,&q\mid i_p
 \end{cases}
 =\ind_{\{q\mid p-1\}}\big(q\ind_{\{q\mid i_p\}}-1\big).
\]

\smallskip\noindent\emph{The two frequency ranges.}
This value also follows in the frequency notation of \cite[(2)]{MN}.
The sum over all $d$ is $q\ind_{\{q\mid p-1\}}$ and the sum over
$c\ne0$ is \eqref{eq:orth}, giving
\[
 \chi_q(p)=\frac1q\sum_{c\in\FF_q^\times}\sum_{d\in\FF_q}
 \eqq((p-1)d-i_pc)
 =\ind_{\{q\mid p-1\}}\big(q\ind_{\{q\mid i_p\}}-1\big).
\]
Summing over $\AAx'_q=\AAx\setminus\{q\}$ gives
\[
 F_q=(q-1)N_q-(P_q-N_q)=qN_q-P_q,
\]
because $q\mid i_p$ implies $q\mid p-1$. To track the term $d=0$,
let $S'_q(c,d)=\sum_{p\in\AAx'_q}\eqq(pd-ci_p)$ for $c\ne0$ and
$d\in\FF_q$. Then
\begin{align*}
 qF_q
 &=\sum_{c,d\ne0}S'_q(c,d)\eqq(-d)+\sum_{c\ne0}S'_q(c,0),\\
 \sum_{c\ne0}S'_q(c,0)
 &=\sum_{p\in\AAx'_q}\big(q\ind_{\{q\mid i_p\}}-1\big)
 =qN_q-(n_q-\ep_q).
\end{align*}
For $p\ne q$ the sum of $\eqq(pd)$ over $d\ne0$ equals $-1$, so
$\sum_{c,d\ne0} S'_q(c,d)=-\sum_{c\ne0}S'_q(c,0)$.
The contribution from $p=q$ to the inner product with $\mathbf v_q$
vanishes by Proposition~\ref{prop:second}. Thus, under either convention,
\begin{align*}
 qY_q
 &=\langle S_q,\mathbf v_q\rangle
   =\sum_{c,d\ne0}S'_q(c,d)\left(\eqq(-d)+\frac1{q-1}\right)\\
 &=qF_q-\left(1+\frac1{q-1}\right)\big(qN_q-(n_q-\ep_q)\big).
\end{align*}
Divide by $q$ and use $qN_q=F_q+P_q$ to obtain
\[
 Y_q=F_q-\frac{F_q+P_q-n_q+\ep_q}{q-1}
    =\frac{q-2}{q-1}F_q+\frac{n_q-\ep_q-P_q}{q-1},
\]
which proves \eqref{eq:character}.

\smallskip\noindent\emph{Comparison of the squared sums.}
Set $a_q=(q-2)/(q-1)$ and $H_q=(n_q-\ep_q-P_q)/(q-1)$.
From $q\ge3$ and $0\le P_q\le n_q-\ep_q\le n$ we have
\[
 \tfrac12\le a_q\le1,\qquad 0\le H_q\le\frac{n}{q-1},
 \qquad 1\le\frac q{q-2}\le3 .
\]
Using $|u+v|^2\le2|u|^2+2|v|^2$ in each direction gives
\begin{align*}
 \DD_q
 &\le3|a_qF_q+H_q|^2
 \le 6\left(|F_q|^2+\frac{n^2}{(q-1)^2}\right),\\
 |F_q|^2
 &=a_q^{-2}|Y_q-H_q|^2
 \le8\left(\DD_q+\frac{n^2}{(q-1)^2}\right).
\end{align*}
The series $\sum_{q>2}(q-1)^{-2}$ converges by comparison with
$\sum_{j\ge2}j^{-2}$. Summing proves the two estimates.
\end{proof}

In the two-frequency estimate \eqref{eq:mn} both frequencies are
nonzero and the normalization is exactly the one in \eqref{eq:ratio}.
For fixed $c,d$ the shift of the first coordinate gives
\[
 \left|\sum_{p\in\AAx_q}\eqq((p-1)d-i_pc)\right|^2
 =|\eqq(-d)S_q(c,d)|^2=|S_q(c,d)|^2 .
\]
The factor $1/q$ in the character formula accompanies the
sum over \emph{all} $d$, including the term evaluated above. The upper comparison in \cite[Lemma~11]{MN} gives
$O((Q^2+x)\pi(x)+\EE(x;0,Q))$ for the nontrivial character energy when $Q\le x^{1-\ep}$ for fixed $\ep>0$.
For the nonlinear character, Propositions~\ref{prop:char}
and~\ref{prop:second} show directly that
\[
 \sum_{2<q\le Q}|F_q|^2
 \ll n^2+\sum_{2<q\le Q}\DD_q
 \le x\pi(x)+\sum_{2<q\le Q}(E_q-\BB_q),
\]
since $n^2\le\pi(x)^2\le x\pi(x)$. Thus the contribution detected
by the row means in Proposition~\ref{prop:short} drops out of this
upper bound for the nonlinear character.

\subsection{Divisors of intermediate size}
Return to the general divisor assignment of \eqref{eq:energy}.
A lower bound for the number of primes with an intermediate divisor
of $f(p)$ translates into energy through $N_q$. We retain the
weighted first-power estimate as well, since it controls the choice
of $Q$ in Theorem~\ref{th:main}.
\begin{lemma}\label{lem:middle}
Let $0<t<v<1$ and $\eta>0$ be fixed. Suppose at least $\eta\pi(x)$
primes $p\in\AAx$ have some prime divisor $q\mid f(p)$ with
$x^t<q\le x^v$. Then for large $x$,
\begin{equation}\label{eq:middle}
 \sum_{x^t<q\le x^v}\frac{\sqrt{\DD_q}}{q}\gg_\eta\pi(x),
 \qquad
 \sum_{x^t<q\le x^v}\DD_q\gg_{t,\eta}\pi(x)^2 x^t\log x.
\end{equation}
\end{lemma}
\begin{proof}
Write $\mathcal I=(x^t,x^v]$ and take $x$ large enough that $x^t>2$.
If $q\mid f(p)$ then $q\mid p-1$, which excludes $p=q$.
Consequently we may use $\AAx$ in the count of $N_q$ for either choice
of $\AAx_q$. Interchanging the finite sums yields
\begin{align*}
 \sum_{q\in\mathcal I}N_q
 &=\sum_{p\in\AAx}\sum_{\substack{q\in\mathcal I\\ q\mid f(p)}}1\\
 &\ge \#\{p\in\AAx:\text{some }q\in\mathcal I
                                      \text{ divides }f(p)\}
 \ge\eta\pi(x).
\end{align*}
The inner sum can exceed one, which is why the first comparison is
a lower bound.

To recover $N_q$ from the projection, use \eqref{eq:scalar} and
$(q-2)/(q-1)\ge1/2$. This gives
\begin{align*}
 \frac q2N_q
 &\le \frac{q(q-2)}{q-1}N_q
     =Y_q+P_q-\frac{n_q-\ep_q}{q-1}\\
 &\le |Y_q|+P_q
     =\sqrt{\frac{q-2}{q}}\,\sqrt{\DD_q}+P_q
 \le\sqrt{\DD_q}+P_q .
\end{align*}
Every prime counted by $P_q$ has the form $1+jq$ with
$1\le j\le (x-1)/q$. Thus $P_q\le\lfloor(x-1)/q\rfloor$ and
\begin{align*}
 \sum_{q\in\mathcal I}\frac{P_q}{q}
 &\le x\sum_{j>\lfloor x^t\rfloor}j^{-2}
 \le x\int_{\lfloor x^t\rfloor}^{\infty}u^{-2}\,du
 =\frac{x}{\lfloor x^t\rfloor}\ll x^{1-t},\\
 \frac{x^{1-t}}{\pi(x)}&\sim\frac{\log x}{x^t}\longrightarrow0 .
\end{align*}
Here the sum in $j$ runs over all integers above the indicated cutoff.
After division by $q$ and summation, the preceding inequalities give
\[
 \sum_{q\in\mathcal I}\frac{\sqrt{\DD_q}}q
 \ge \frac12\sum_{q\in\mathcal I}N_q-\sum_{q\in\mathcal I}\frac{P_q}q
 \ge\frac{\eta}{2}\pi(x)-o(\pi(x))\ge\frac{\eta}{4}\pi(x).
\]

To retain the logarithmic factor when squaring, estimate the sum of
$q^{-2}$ over primes. For real $y\ge3$, the prime number theorem gives
$\pi(u)\le C u/\log u$ for $u\ge3$ with an absolute $C$. Thus
\begin{align*}
 \sum_{q>y}q^{-2}
 &=\sum_{j\ge0}\sum_{2^jy<q\le2^{j+1}y}q^{-2}
 \le\sum_{j\ge0}\frac{\pi(2^{j+1}y)}{(2^j y)^2}\\
 &\le\frac{2C}{y\log y}\sum_{j\ge0}2^{-j}
 =\frac{4C}{y\log y}.
\end{align*}
Apply this with $y=x^t$. Cauchy--Schwarz gives
\begin{align*}
 \frac{\eta^2}{16}\pi(x)^2
 &\le\left(\sum_{q\in\mathcal I}\frac{\sqrt{\DD_q}}q\right)^2\\
 &\le\left(\sum_{q\in\mathcal I}\DD_q\right)
       \left(\sum_{q\in\mathcal I}q^{-2}\right)
 \le\frac{4C}{t x^t\log x}\sum_{q\in\mathcal I}\DD_q .
\end{align*}
Multiplying through by $t x^t\log x/(4C)$ gives
$\sum_{q\in\mathcal I}\DD_q\ge(t\eta^2/(64C))\pi(x)^2x^t\log x$.
\end{proof}

\room[9]
\section{Small prime factors of shifted primes}\label{sec:moments}

To apply either projection to many primes, we need the size of the
part of $p-1$ supported on small primes and the frequency of larger
prime divisors in a specified interval. Both estimates follow from
the distribution of primes in arithmetic progressions.

In the estimates of this section and their applications in
Section~\ref{sec:bounds}, $p$ is sampled uniformly from all primes
up to $x$, including $2$. For a set $\mathcal S$ of primes and a real function
$F$ on the primes, write
\[
 \Px\{p\in\mathcal S\}
   =\frac{1}{\pi(x)}\sum_{p\le x}\ind_{\{p\in\mathcal S\}},
 \qquad
 \Ex[F]=\frac{1}{\pi(x)}\sum_{p\le x}F(p).
\]
For a prime $r$ let $v_r(m)$ be the exponent of $r$ in the positive
integer $m$. For fixed $0<t<1/2$ put
\[
 W_t(p)=\frac{1}{\log x}\sum_{r\le x^t}v_r(p-1)\log r,
\]
where $r$ ranges over all primes, including $2$. Exponentiating gives
\[
 1\le x^{W_t(p)}=\prod_{r\le x^t}r^{v_r(p-1)}\le p-1\le x .
\]
Thus $0\le W_t\le1$. The product is the largest divisor of $p-1$
supported on primes at most $x^t$, since it includes each such prime
with its full multiplicity in $p-1$.

\subsection{Primes in progressions and the upper interval}
We use an average estimate up to a logarithmic factor below $\sqrt x$
and an upper bound for each of the remaining moduli.
Let $\pi(x;d,a)$ count primes up to $x$ congruent to $a$ modulo $d$,
let $\ph(d)=\#(\mathbb Z/d\mathbb Z)^\times$ be Euler's totient
function, with $\ph(1)=1$, and let
$\Li(x)=\int_2^x du/\log u$. For a sufficiently large fixed $B>0$
put $D=\sqrt x/(\log x)^B$. We use the Brun--Titchmarsh inequality
for $2\le d<x$ and the Bombieri--Vinogradov theorem up to $D$
\cite[Theorem~2.7 with the remarks following it, and Theorem~3.4]{Ford}.
They give, respectively,
\begin{align}
 \pi(x;d,1)&\le\frac{2x}{\ph(d)\log(x/d)},\label{eq:bt}\\
 \sum_{2\le d\le D}
 \left|\pi(x;d,1)-\frac{\Li(x)}{\ph(d)}\right|
 &\ll\frac{x}{(\log x)^4}.\label{eq:bv}
\end{align}
If $2\le d\le\sqrt x\log x$, then
$\log(x/d)\ge\frac12\log x-\log\log x\ge\frac13\log x$ for large $x$.
The prime number theorem and \eqref{eq:bt} therefore give
\[
 \Px\{d\mid p-1\}
 =\frac{\pi(x;d,1)}{\pi(x)}
 \le\frac{6}{\ph(d)}\frac{x}{\pi(x)\log x}
 \ll\frac{1}{\ph(d)}.
\]

\begin{lemma}\label{lem:tail}
For every fixed $0<v<1/2$,
\begin{equation}\label{eq:tail}
 \Px\{\text{some }q\mid p-1\text{ satisfies }x^v<q\le\sqrt{x}\log x\}
 \le\log(1/(2v))+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Put $y=\sqrt{x}\log x$ and denote the event in \eqref{eq:tail} by
$\mathcal L_v$. Since $D/x^v=x^{1/2-v}/(\log x)^B\to\infty$, we have
$x^v<D<y$ for sufficiently large $x$. Pointwise in $p$,
\[
 \ind_{\mathcal L_v}(p)\le\sum_{x^v<q\le y}\ind_{\{q\mid p-1\}}.
\]
Taking expectations and splitting the sum at $D$ gives
\[
 \Px(\mathcal L_v)\le
 \sum_{x^v<q\le D}\frac{\pi(x;q,1)}{\pi(x)}
 +\sum_{D<q\le y}\frac{\pi(x;q,1)}{\pi(x)}.
\]

We first evaluate the reciprocal-prime sums that occur in both ranges.
Suppose $u\to\infty$, $w\ge u$ and $\log w/\log u$ is bounded.
Partial summation gives
\[
 \sum_{u<q\le w}\frac1q
 =\frac{\pi(w)}{w}-\frac{\pi(u)}u+\int_u^w\frac{\pi(s)}{s^2}\,ds .
\]
The two boundary terms are $O(1/\log u)$. For the integral, put
$\epsilon(u)=\sup_{s\ge u}|\pi(s)\log s/s-1|$, which tends to zero
by the prime number theorem. Then
\[
 \left|\int_u^w\frac{\pi(s)}{s^2}\,ds-\int_u^w\frac{ds}{s\log s}\right|
 \le\epsilon(u)\int_u^w\frac{ds}{s\log s}
 =\epsilon(u)\log\frac{\log w}{\log u}=o(1).
\]
The replacement of $1/q$ by $1/(q-1)$ costs at most
\[
 \sum_{u<q\le w}\frac1{q(q-1)}
 \le \sum_{m>u}\left(\frac1{m-1}-\frac1m\right)
 =\frac1{\lfloor u\rfloor}.
\]
Consequently $\sum_{u<q\le w}1/(q-1)=\log(\log w/\log u)+o(1)$.

In the first range, $\ph(q)=q-1$ and the sum of the absolute
errors over the prime moduli is bounded by that over all moduli in
\eqref{eq:bv}. In particular,
\begin{align*}
 \left|\sum_{x^v<q\le D}\frac{\pi(x;q,1)}{\pi(x)}
     -\frac{\Li(x)}{\pi(x)}\sum_{x^v<q\le D}\frac1{q-1}\right|
 &\le \frac{1}{\pi(x)}\sum_{2\le d\le D}
     \left|\pi(x;d,1)-\frac{\Li(x)}{\ph(d)}\right|\\
 &\ll\frac{x}{\pi(x)(\log x)^4}\ll(\log x)^{-3}.
\end{align*}
Since $\Li(x)/\pi(x)\to1$ and
\[
 \frac{\log D}{\log(x^v)}
 =\frac{1}{2v}-\frac{B\log\log x}{v\log x}\longrightarrow\frac{1}{2v},
\]
the first range contributes $\log(1/(2v))+o(1)$. For the second range
the uniform bound following \eqref{eq:bv} gives
\[
 0\le\sum_{D<q\le y}\frac{\pi(x;q,1)}{\pi(x)}
 \ll\sum_{D<q\le y}\frac1{q-1}
 =\log\left(\frac{\tfrac12\log x+\log\log x}
                  {\tfrac12\log x-B\log\log x}\right)+o(1)=o(1).
\]
Adding the estimates proves \eqref{eq:tail}.
\end{proof}

\subsection{Three moments of the small-prime part}
The interval estimate bounds one exceptional set. To show that a
positive proportion of the other primes have small $W_t$, we also
need its first few moments, including the endpoint $3t=1/2$.

\begin{lemma}\label{lem:mom}
For $j\in\{1,2,3\}$ with $jt\le1/2$,
\begin{equation}\label{eq:mom}
 \Ex[(W_t/t)^j]\longrightarrow\kappa_j,\qquad
 (\kappa_1,\kappa_2,\kappa_3)=(1,3/2,17/6).
\end{equation}
\end{lemma}
\begin{proof}
Fix $j$ and $t$ in the stated range. We first reduce $W_t/t$ to a sum
of divisibility indicators whose joint moments can be evaluated by
\eqref{eq:bv}. We then compute the contribution of every pattern of
equalities among the primes indexing a tuple.

\smallskip\noindent\emph{Removing repeated prime powers.}
For $r\le x^t$ put $a_r=\log r/(t\log x)$, so $0<a_r\le1$, and let
\[
 V_0(p)=\sum_{r\le x^t}a_r\ind_{\{r\mid p-1\}} .
\]
Since $v_r(p-1)=\sum_{k\ge1}\ind_{\{r^k\mid p-1\}}$, we have
\begin{align*}
 \frac{W_t(p)}t-V_0(p)
   &=\sum_{r\le x^t}a_r\sum_{k\ge2}\ind_{\{r^k\mid p-1\}},\\
 \Ex[W_t/t-V_0]
   &=\sum_{r\le x^t}a_r\sum_{k\ge2}\frac{\pi(x;r^k,1)}{\pi(x)}.
\end{align*}
Only terms with $r^k\le x-1$ can contribute. For $r^k\le\sqrt x$
the uniform estimate following \eqref{eq:bv} applies. Using
$\ph(r^k)=r^{k-1}(r-1)$, we obtain
\[
 \sum_{k\ge2}\frac1{\ph(r^k)}
 =\frac1{r-1}\sum_{h\ge1}r^{-h}
 =\frac1{(r-1)^2}.
\]
Extending the resulting positive sum to all primes $r$ gives
\[
 \sum_{r\le x^t}a_r
       \sum_{\substack{k\ge2\\r^k\le\sqrt x}}\frac{\pi(x;r^k,1)}{\pi(x)}
 \ll\frac1{t\log x}\sum_r\frac{\log r}{(r-1)^2}
 \ll_t\frac1{\log x},
\]
since $\sum_{m\ge2}(\log m)/(m-1)^2$ converges.

For $r^k>\sqrt x$, every counted prime is of the form $1+h r^k$
with $1\le h\le(x-1)/r^k$. Thus $\pi(x;r^k,1)\le x/r^k$.
For each $r$ let $k_0$ be the least integer $k\ge2$ with
$r^k>\sqrt x$. Then
\[
 \sum_{k\ge k_0}\pi(x;r^k,1)
 \le \frac{x}{r^{k_0}}\sum_{h\ge0}r^{-h}
 =\frac{x}{r^{k_0}(1-1/r)}\le2\sqrt x .
\]
Using $a_r\le1$ and at most $x^t$ choices of $r$ bounds this part by
\[
 \sum_{r\le x^t}a_r
      \sum_{\substack{k\ge2\\r^k>\sqrt x}}\frac{\pi(x;r^k,1)}{\pi(x)}
 \le\frac{2x^{1/2+t}}{\pi(x)}
 \ll x^{t-1/2}\log x=o(1),
\]
where the strict inequality $t<1/2$ is used. Hence
$\Ex[W_t/t-V_0]=o(1)$.

\smallskip\noindent\emph{Truncating the prime range.}
With $B$ as in \eqref{eq:bv}, set
\[
 z=\frac{x^t}{(\log x)^B},\qquad
 V(p)=\sum_{r\le z}a_r\ind_{\{r\mid p-1\}} .
\]
We have $z\to\infty$ and $x^t\le\sqrt x$. By \eqref{eq:bt} and the
reciprocal-prime calculation in the proof of Lemma~\ref{lem:tail},
\begin{align*}
 0\le\Ex[V_0-V]
 &=\sum_{z<r\le x^t}a_r\frac{\pi(x;r,1)}{\pi(x)}
 \ll\sum_{z<r\le x^t}\frac1{r-1}\\
 &=\log\left(\frac{t\log x}{t\log x-B\log\log x}\right)+o(1)=o(1).
\end{align*}
Thus $\Ex[W_t/t-V]=o(1)$. To pass to higher moments, for
$0\le w\le u\le1/t$ use
\[
 0\le u^j-w^j=(u-w)\sum_{h=0}^{j-1}u^{j-1-h}w^h
 \le jt^{1-j}(u-w).
\]
Applying this with $u=W_t(p)/t$ and $w=V(p)$ gives
\[
 0\le\Ex[(W_t/t)^j]-\Ex[V^j]
 \le jt^{1-j}\Ex[W_t/t-V]=o(1).
\]

\smallskip\noindent\emph{Counting tuples at a fixed modulus.}
Let $\mathcal R_z$ be the set of primes at most $z$. For an ordered
tuple $\mathbf r=(r_1,\ldots,r_j)\in\mathcal R_z^j$, let
$S(\mathbf r)=\{r_1,\ldots,r_j\}$ be the set of its distinct entries
and put
\[
 d(\mathbf r)=\prod_{r\in S(\mathbf r)}r,\qquad
 a(\mathbf r)=\prod_{h=1}^j a_{r_h}.
\]
The identity
$\prod_{h=1}^j\ind_{\{r_h\mid p-1\}}=\ind_{\{d(\mathbf r)\mid p-1\}}$
holds even for repeated entries, since an indicator equals each of
its positive integer powers. Every such modulus is squarefree and
satisfies
\[
 d(\mathbf r)\le z^j
 =\frac{x^{jt}}{(\log x)^{Bj}}
 \le \frac{\sqrt x}{(\log x)^B}=D .
\]
In particular at $j=3$ and $t=1/6$ the ratio $z^3/D$ is
$(\log x)^{-2B}$. For $2\le d\le D$ define
\[
 \gamma_j(d)=\sum_{\substack{\mathbf r\in\mathcal R_z^j\\d(\mathbf r)=d}}
           a(\mathbf r).
\]
If $\gamma_j(d)>0$, the possible entries of each tuple are precisely the
prime factors of $d$, of which there are at most $j$. Thus at most
$j^j$ tuples occur and $0\le \gamma_j(d)\le j^j$ by $a_r\le1$. Grouping
the expansion of $V^j$ by $d$ gives
\[
 \Ex[V^j]
 =\sum_{\mathbf r\in\mathcal R_z^j}
      a(\mathbf r)\frac{\pi(x;d(\mathbf r),1)}{\pi(x)}
 =\frac1{\pi(x)}\sum_{2\le d\le D}\gamma_j(d)\pi(x;d,1).
\]
For $u_r=1/(r-1)$ the main term after removing $\Li(x)/\pi(x)$ is
\[
 \mathcal U_j=\sum_{2\le d\le D}\frac{\gamma_j(d)}{\ph(d)}
 =\sum_{\mathbf r\in\mathcal R_z^j}
      a(\mathbf r)\prod_{r\in S(\mathbf r)}u_r ,
\]
since $\ph(d(\mathbf r))=\prod_{r\in S(\mathbf r)}(r-1)$. By
\eqref{eq:bv},
\begin{align*}
 \left|\Ex[V^j]-\frac{\Li(x)}{\pi(x)}\mathcal U_j\right|
 &\le\frac{j^j}{\pi(x)}
     \sum_{2\le d\le D}\left|\pi(x;d,1)-\frac{\Li(x)}{\ph(d)}\right|\\
 &\ll_j\frac{x}{\pi(x)(\log x)^4}\ll_j(\log x)^{-3}.
\end{align*}

\smallskip\noindent\emph{The single-prime sums.}
To evaluate $\mathcal U_j$ put
$H_{k,\ell}=\sum_{r\le z}a_r^k u_r^\ell$ for $1\le k,\ell\le3$.
For $\ell=1$, the error incurred by using $1/r$ is bounded before
normalization by
\[
 0\le \sum_{r\le z}(\log r)^k\left(\frac1{r-1}-\frac1r\right)
 \le \sum_{m\ge2}\frac{(\log m)^k}{m(m-1)}=O_k(1).
\]
Write $\vartheta(y)=\sum_{r\le y}\log r$ and
$\lambda_k(y)=(\log y)^{k-1}/y$. Partial summation gives
\[
 \sum_{r\le z}\frac{(\log r)^k}r
 =\vartheta(z)\lambda_k(z)-\int_2^z\vartheta(y)\lambda'_k(y)\,dy .
\]
Replacing $\vartheta(y)$ by $y$ here gives
\begin{align*}
 z\lambda_k(z)-\int_2^z y\lambda'_k(y)\,dy
 &=2\lambda_k(2)+\int_2^z\lambda_k(y)\,dy\\
 &=2\lambda_k(2)+\frac{(\log z)^k-(\log 2)^k}k.
\end{align*}
To bound the error, fix $\epsilon>0$ and choose $y_0\ge3$ such that
$|\vartheta(y)-y|\le\epsilon y$ for $y\ge y_0$ by the prime number
theorem. Since
\[
 \lambda'_k(y)=\frac{(\log y)^{k-1}}{y^2}
       \left(\frac{k-1}{\log y}-1\right),
 \qquad y|\lambda'_k(y)|\ll_k\frac{(\log y)^{k-1}}{y}
 \quad(y\ge2),
\]
the absolute error for $z\ge y_0$ is at most
\begin{align*}
 &\int_2^{y_0}|\vartheta(y)-y|\,|\lambda'_k(y)|\,dy
 +\epsilon\left(z|\lambda_k(z)|+\int_{y_0}^z y|\lambda'_k(y)|\,dy\right)\\
 &\hspace{25mm}=O_{k,y_0}(1)+O_k(\epsilon(\log z)^k).
\end{align*}
After division by $(\log z)^k$, the first integral tends to zero and
the limit superior of the remaining bound is $O_k(\epsilon)$.
Letting $\epsilon\to0$ gives
\[
 H_{k,1}
 =\frac1{(t\log x)^k}\left(\frac{(\log z)^k}k+o((\log z)^k)\right)
 \longrightarrow\frac1k
\]
because $\log z/(t\log x)=1-B\log\log x/(t\log x)\to1$.
For $\ell=2,3$ the diagonal terms admit the direct bound
\[
 0\le H_{k,\ell}
 \le\frac{1}{(t\log x)^k}\sum_{m\ge2}\frac{(\log m)^k}{(m-1)^2}
 \ll_{k,t}(\log x)^{-k}=o(1).
\]

\smallskip\noindent\emph{Repeated entries and the three limits.}
In the following sums each prime index ranges over $\mathcal R_z$.
An entry repeated $k$ times carries weight $a_r^k u_r$, since $r$
occurs just once in $d(\mathbf r)$. For one or two entries this gives
\begin{align*}
 \mathcal U_1&=\sum_r a_ru_r=H_{1,1},\\
 \mathcal U_2&=\sum_{r\ne s}a_ru_r a_su_s+\sum_r a_r^2u_r
  =H_{1,1}^2-H_{2,2}+H_{2,1}.
\end{align*}
In the last equality the unrestricted product includes the diagonal
$\sum_r a_r^2u_r^2=H_{2,2}$. For three entries, begin with
$H_{1,1}^3$. Imposing any one pair equality contributes
$\sum_{r,s}a_r^2u_r^2a_su_s=H_{2,2}H_{1,1}$. Any two pair equalities,
or all three, force the triple equality with weight $H_{3,3}$. Thus
inclusion and exclusion give
\[
 \sum_{\substack{r,s,h\\\text{pairwise distinct}}}
      a_ru_r a_su_s a_hu_h
 =H_{1,1}^3-3H_{2,2}H_{1,1}+3H_{3,3}-H_{3,3}.
\]
If exactly two entries agree, the singleton can occupy any of three
positions. This part of $\mathcal U_3$ is
\[
 3\sum_{r\ne s}a_r^2u_r a_su_s
 =3\left(\sum_r a_r^2u_r\sum_s a_su_s-\sum_r a_r^3u_r^2\right)
 =3(H_{2,1}H_{1,1}-H_{3,2}).
\]
The all-equal tuples contribute $\sum_r a_r^3u_r=H_{3,1}$. Adding
the three disjoint cases yields the exact identity
\[
 \mathcal U_3
 = H_{1,1}^3+3H_{1,1}(H_{2,1}-H_{2,2})
   +H_{3,1}-3H_{3,2}+2H_{3,3}.
\]
Substituting the limits of $H_{k,\ell}$ gives
\[
 \mathcal U_1\to1,\qquad
 \mathcal U_2\to1^2+\tfrac12=\tfrac32,\qquad
 \mathcal U_3\to1^3+3\cdot1\cdot\tfrac12+\tfrac13=\tfrac{17}6.
\]
For each $j$ with $jt\le1/2$ the two approximations above give
$\Ex[(W_t/t)^j]=\Ex[V^j]+o(1)=(\Li(x)/\pi(x))\mathcal U_j+o(1)$.
Since $\Li(x)/\pi(x)\to1$, this proves \eqref{eq:mom}.
\end{proof}

\subsection{From a weighted estimate to a positive proportion}\label{sec:large-factor}
Proposition~\ref{prop:short} uses a positive proportion of primes at each
large $x$. Theorem~2 of Baker and Harman \cite{BH} is stated as an
infinitude result. We spell out how the stronger input in its proof,
\cite[(7.1)]{BH} with shift $1$, gives the form recorded in
\cite[Lemma~19]{KP}. The argument also explains why a bound on an
interval of prime factors is sufficient.

\begin{lemma}\label{lem:large-factor}
Fix $1/2<\lambda<1$. Suppose that for some $\delta>0$ and all
sufficiently large $x$,
\[
 \sum_{\sqrt x<r\le x^\lambda}\pi(x;r,1)\log r
 \le \left(\frac12-\delta\right)x ,
\]
where $r$ runs over primes. Then for all sufficiently large $x$,
\[
 \#\{p\le x:\text{some prime }r\mid p-1\text{ satisfies }r>x^\lambda\}
 \ge\frac{\delta}{2}\frac{x}{\log x}.
\]
\end{lemma}
\begin{proof}
Extend the definition of $W_t$ to $t=1/2$ by the same finite sum.
For $0<t<1/2$ fixed, the difference $W_{1/2}(p)-W_t(p)$ is at most
one, and it vanishes if $p-1$ has no prime factor in $(x^t,\sqrt x]$.
Consequently Lemmas~\ref{lem:tail} and~\ref{lem:mom} give
\begin{align*}
 \Ex[W_t]&=t+o(1),\\
 0\le\Ex[W_{1/2}]-\Ex[W_t]
 &\le \Px\{\exists\, r\text{ prime}:r\mid p-1,\ x^t<r\le\sqrt x\}\\
 &\le\log(1/(2t))+o(1).
\end{align*}
Here $x^t>2$ for large $x$, so the restriction to odd primes in
\eqref{eq:tail} is harmless. Taking lower and upper limits in $x$
at fixed $t$ yields
\[
 t\le\liminf_{x\to\infty}\Ex[W_{1/2}]
 \le\limsup_{x\to\infty}\Ex[W_{1/2}]\le t+\log(1/(2t)).
\]
Now let $t$ increase to $1/2$. The two endpoints tend to $1/2$,
so, by $\pi(x)\log x\sim x$,
\[
 \sum_{p\le x}\sum_{r\le\sqrt x}v_r(p-1)\log r
 =\pi(x)\log x\,\Ex[W_{1/2}]=\frac{x}{2}+o(x).
\]

On the other hand $0\le \log p-\log(p-1)
=\log(1+1/(p-1))\le1/(p-1)$. Summing and using the prime number theorem,
\[
 \sum_{p\le x}\log(p-1)
 =\vartheta(x)+O\!\left(\sum_{j\le x,\ j\ge1}\frac1j\right)
 =x+o(x),
\]
where $\vartheta(x)=\sum_{p\le x}\log p$. A prime $r>\sqrt x$ occurs
in $p-1$ with multiplicity at most one, since $r^2>x>p-1$.
Factoring $p-1$ and subtracting the small-prime contribution gives
\begin{align*}
 \sum_{\sqrt x<r\le x}\pi(x;r,1)\log r
 &=\sum_{p\le x}\left(\log(p-1)-
           \sum_{r\le\sqrt x}v_r(p-1)\log r\right)\\
 &=\frac{x}{2}+o(x).
\end{align*}
The assumed upper bound now gives
\[
 \sum_{x^\lambda<r\le x}\pi(x;r,1)\log r
 \ge\frac{x}{2}+o(x)-\left(\frac12-\delta\right)x
 \ge\frac{\delta x}{2}
\]
for sufficiently large $x$. Two distinct primes $r_1,r_2>x^\lambda$
cannot both divide $p-1$, since their product exceeds $x^{2\lambda}>x$.
Thus each prime $p$ contributes at most $\log x$ to this last sum.
Dividing by $\log x$ proves the bound.
\end{proof}

The estimate \cite[(7.1)]{BH} provides the hypothesis of
Lemma~\ref{lem:large-factor} for $\lambda=677/1000$ and a fixed
positive $\delta$. For $p\le x$, the inequality $r>x^\lambda$
implies $r>p^\lambda$. Consequently the set $\mathcal L(x)$ of
Proposition~\ref{prop:short} satisfies
\[
 \frac{\#\mathcal L(x)}{\pi(x)}
 \ge \frac{\delta}{2}\frac{x}{\pi(x)\log x}\ge\frac{\delta}{4}
\]
for all sufficiently large $x$. This supplies an admissible $\rho$.
The remaining arguments use only Lemmas~\ref{lem:tail}
and~\ref{lem:mom} from this section.

\section{Proofs of the lower bounds}\label{sec:bounds}
The moments in Section~\ref{sec:moments} measure the small prime
factors of $p-1$. To apply the projections of
Section~\ref{sec:projections}, we must turn these moments into
information about the chosen divisor $f(p)$. The first step is to
count the primes for which every prime factor of $f(p)$ lies below a
prescribed threshold and the part of $p-1$ supported on small primes
has limited size.

Fix $0<t<v<1/2$ and $0<b<v$. For a positive divisor $f(p)$ of $p-1$
on $\AAx$, write
\[
 \mathcal G_{t,b,v}
 =\{p\in\AAx: W_t(p)\le b,\ 
       r\le x^v\ \text{for every prime }r\mid f(p)\}.
\]
The dependence on $x$ is implicit. The two bounds for the size of
this set below distinguish the cutoff in \eqref{eq:hyp} from the
stronger one available in rank two.

\begin{lemma}\label{lem:alternative}
Under \eqref{eq:hyp},
\[
 \frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 \ge \Px\{W_t\le b\}-\log(1/(2v))-o(1).
\]
If also $\#\{p\in\AAx:f(p)>x^v\}=o(\pi(x))$, then
\[
 \frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 \ge \Px\{W_t\le b\}-o(1).
\]
Every prime in $\mathcal G_{t,b,v}$ satisfies
\begin{equation}\label{eq:alternative}
 f(p)\le x^b\qquad\text{or}\qquad
 q\mid f(p)\ \text{for some }x^t<q\le x^v .
\end{equation}
For fixed $\eta>0$, if $\#\mathcal G_{t,b,v}\ge\eta\pi(x)$,
one of these alternatives holds for at least $\eta\pi(x)/2$ primes.
For all sufficiently large $x$ with this property,
\begin{equation}\label{eq:min}
 \EE(x;x^t,x^v)\gg_{t,b,v,\eta}\pi(x)^2
 \min\left\{\frac{x^{v-b}}{\log x},\,x^t\log x\right\}.
\end{equation}
\end{lemma}
\begin{proof}
For $y>0$ put $\mathcal X(y)=\{p\in\AAx:f(p)>y\}$ and write
$B_x=\sqrt{x}\log x$. Within the set of all primes up to $x$, put
\[
 \mathcal W=\{p\le x:W_t(p)\le b\},\qquad
 \mathcal J_v=\{p\le x:q\mid p-1\ \text{for some }x^v<q\le B_x\}.
\]
Take $x$ large enough that $x^t>2$. If $p\in\mathcal W\cap\AAx$
and $p\notin\mathcal X(B_x)$, any prime factor $q>x^v$ of $f(p)$
would satisfy
\[
 x^v<q\le f(p)\le B_x,\qquad q\mid f(p)\mid p-1.
\]
Such a prime $p$ belongs to $\mathcal J_v$. We have proved the
inclusion
\[
 \mathcal W\setminus\mathcal G_{t,b,v}
 \subseteq(\mathcal W\setminus\AAx)\cup\mathcal X(B_x)\cup\mathcal J_v .
\]
Since $\#\mathcal W=\pi(x)\Px\{W_t\le b\}$ and
$\#(\mathcal W\setminus\AAx)\le\pi(x)-n$, it follows that
\begin{align*}
 \frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 &\ge \Px\{W_t\le b\}
 -\frac{\pi(x)-n}{\pi(x)}
 -\frac{\#\mathcal X(B_x)}{\pi(x)}
 -\frac{\#\mathcal J_v}{\pi(x)}\\
 &\ge \Px\{W_t\le b\}-\log(1/(2v))-o(1).
\end{align*}
The two fractions involving $n$ and $\mathcal X(B_x)$ tend to zero
by \eqref{eq:hyp}, and \eqref{eq:tail} bounds the last one. With the
stronger size restriction, $f(p)\le x^v$ already places each of its
prime factors below or at $x^v$. In this case
\[
 (\mathcal W\cap\AAx)\setminus\mathcal X(x^v)\subseteq\mathcal G_{t,b,v},
 \qquad
 \frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 \ge\Px\{W_t\le b\}-\frac{\pi(x)-n+\#\mathcal X(x^v)}{\pi(x)}.
\]
This proves the second estimate.

Now take $p\in\mathcal G_{t,b,v}$ for which the second alternative in
\eqref{eq:alternative} fails. All prime factors of $f(p)$ are at most
$x^t$. The divisibility $f(p)\mid p-1$ implies
$v_r(f(p))\le v_r(p-1)$ for each prime $r$, so
\[
 \log f(p)=\sum_{r\le x^t}v_r(f(p))\log r
 \le\sum_{r\le x^t}v_r(p-1)\log r
 =W_t(p)\log x\le b\log x .
\]
Exponentiating proves the first alternative, including $f(p)=1$
when the sum is zero. Write $n_{\rm s}$ and $n_{\rm d}$ for the
numbers of primes in $\mathcal G_{t,b,v}$ satisfying the first and
second alternatives, respectively. Even if the two sets overlap,
\[
 2\max(n_{\rm s},n_{\rm d})\ge n_{\rm s}+n_{\rm d}
 \ge\#\mathcal G_{t,b,v}\ge\eta\pi(x).
\]
If $n_{\rm s}\ge\eta\pi(x)/2$, then $x^v/2>x^t$ for large $x$
since $x^{v-t}/2\to\infty$. By \eqref{eq:both} and
Lemma~\ref{lem:small} with proportion $\eta/2$,
\[
 \EE(x;x^t,x^v)
 \ge\sum_{x^v/2<q\le x^v}\BB_q
 \gg_{b,v,\eta}\frac{\pi(x)^2 x^{v-b}}{\log x}.
\]
If $n_{\rm d}\ge\eta\pi(x)/2$, the second bound of \eqref{eq:middle}
with the same proportion gives
\[
 \EE(x;x^t,x^v)
 \ge\sum_{x^t<q\le x^v}\DD_q
 \gg_{t,\eta}\pi(x)^2 x^t\log x.
\]
For each $x$ at least one bound holds. Taking the smaller of their
two positive constants gives \eqref{eq:min}.
\end{proof}

\subsection{The fixed cutoff}
At $Q=x^{1/3}$ the denominator in \eqref{eq:ratio} is $2x\pi(x)$.
To obtain a factor $x^t$ after division, the second term in
\eqref{eq:min} suffices, since $\pi(x)\log x\sim x$. We choose
$b$ so that $v-b>t$ and use the three moments to show that
$\mathcal G_{t,b,v}$ still contains a positive proportion of the primes.

\begin{proof}[Proof of \eqref{eq:one} in Theorem~\ref{th:main}]
Take $t=1/8$, $v=1/3$, $b=33/160$ and put $U=W_t/t$.
The event $W_t\le b$ is $U\le b/t=33/20$. For $u\ge0$ consider
\[
 g_1(u)=(1-3u/5)(1+u/4)^2
 =1-\frac{u}{10}-\frac{19u^2}{80}-\frac{3u^3}{80}.
\]
Its derivative is $-1/10-19u/40-9u^2/80<0$, and
\[
 g_1(0)=1,\qquad
 g_1(33/20)=\left(1-\frac{99}{100}\right)
             \left(1+\frac{33}{80}\right)^2
 =\frac{12769}{640000}<\frac1{50}.
\]
Thus $g_1(u)-1/50\le 1$ up to the threshold and
$g_1(u)-1/50<0$ above it. Averaging the pointwise inequality
$g_1(u)-1/50\le\ind_{\{u\le33/20\}}$ gives
\[
 \Px\{W_t\le b\}=\Ex[\ind_{\{U\le33/20\}}]
 \ge \Ex[g_1(U)]-\frac1{50}.
\]
Since $3t=3/8<1/2$, Lemma~\ref{lem:mom} applies to all three
powers of $U$. In particular
\begin{align*}
 \Ex[g_1(U)]
 &=1-\frac1{10}\Ex[U]-\frac{19}{80}\Ex[U^2]
                  -\frac3{80}\Ex[U^3]\\
 &=1-\frac1{10}-\frac{19}{80}\frac32
                  -\frac3{80}\frac{17}6+o(1)
 =\frac7{16}+o(1).
\end{align*}
The first bound in Lemma~\ref{lem:alternative} now yields
\[
 \liminf_{x\to\infty}\frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 \ge \frac7{16}-\frac1{50}-\log(3/2).
\]
For $y>0$, integrating $1/(1+s)=1-s+s^2-s^3/(1+s)$ gives
\[
 \log(1+y)=y-\frac{y^2}{2}+\frac{y^3}{3}
             -\int_0^y\frac{s^3}{1+s}\,ds
 < y-\frac{y^2}{2}+\frac{y^3}{3}.
\]
At $y=1/2$ the upper bound is $1/2-1/8+1/24=5/12$. Since
$7/16-1/50-5/12=1/1200$, we may take $\eta=1/1200$ in
\eqref{eq:min} for all sufficiently large $x$.

For these parameters $v-b=(160-99)/480=61/480$ and $t=60/480$,
so
\[
 \frac{x^{v-b}/\log x}{x^t\log x}
 =\frac{x^{1/480}}{(\log x)^2}\longrightarrow\infty .
\]
The minimum in \eqref{eq:min} is therefore $x^{1/8}\log x$ for
large $x$. Substituting into \eqref{eq:ratio} gives
\begin{align*}
 R(x;x^{1/8},x^{1/3})
 &=\frac{\EE(x;x^{1/8},x^{1/3})}{2x\pi(x)}
 \gg\frac{\pi(x)^2 x^{1/8}\log x}{2x\pi(x)}\\
 &=\frac{x^{1/8}}2\frac{\pi(x)\log x}{x}
 \gg x^{1/8},
\end{align*}
where the last factor $\pi(x)\log x/x$ tends to one.
\end{proof}

\subsection{A variable cutoff}
To gain a larger power, we allow the upper modulus to vary.
A large count of small values will give a bound already at
$Q=x^{1/3}$. In the other case we retain the weighted sum
from \eqref{eq:middle} to track the cost of the denominator
$Q^3+x$ separately on each block.

\begin{proof}[Proof of \eqref{eq:two} in Theorem~\ref{th:main}]
Set $t=1/6$, $v=5/12$, $b=999/6000$ and $U=W_t/t$. We first
show that the alternatives in Lemma~\ref{lem:alternative} cover a
positive proportion with these new parameters. Put
\[
 g_2(u)=(1-u)(1-3u/8)^2
 =1-\frac74u+\frac{57}{64}u^2-\frac9{64}u^3 .
\]
Here $b/t=999/1000$. On $0\le u\le1$ the square is between zero
and one, so $0\le g_2(u)\le 1-u$. On $u\ge1$ the first factor
is nonpositive. Hence
\[
 g_2(u)\le
 \begin{cases}
 1 & (0\le u\le999/1000),\\
 1/1000 & (999/1000<u\le1),\\
 0 & (u>1).
 \end{cases}
\]
It follows that $\ind_{\{u\le999/1000\}}\ge g_2(u)-1/1000$
for all $u\ge0$. At the endpoint $3t=1/2$ all three moments in
\eqref{eq:mom} are available, and
\begin{align*}
 \Px\{W_t\le b\}
 &\ge \Ex[g_2(U)]-\frac1{1000}\\
 &=1-\frac74\Ex[U]+\frac{57}{64}\Ex[U^2]
               -\frac9{64}\Ex[U^3]-\frac1{1000}\\
 &=1-\frac74+\frac{57}{64}\frac32-\frac9{64}\frac{17}6
             -\frac1{1000}+o(1)
 =\frac3{16}-\frac1{1000}+o(1).
\end{align*}
The logarithmic bound proved above at $y=1/5$ gives
$\log(6/5)<1/5-1/50+1/375$. Since $1/(2v)=6/5$,
Lemma~\ref{lem:alternative} yields
\begin{align*}
 \liminf_{x\to\infty}\frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 &\ge\frac3{16}-\frac1{1000}-\log(6/5)\\
 &>\frac3{16}-\frac1{1000}
        -\left(\frac15-\frac1{50}+\frac1{375}\right)
 =\frac{23}{6000}.
\end{align*}
Take $\eta=23/6000$. For every sufficiently large $x$ at least
one alternative holds on $\eta\pi(x)/2$ or more primes.

Write $R_*=\sup_{x^{1/3}\le Q\le x^v} R(x;x^t,Q)$. For fixed $x$
the maximum is attained. Indeed, the sets $\AAx_q$ are fixed
independently of $Q$. For any admissible $Q$, let $Q'$ be the largest
of $x^{1/3}$ and all prime levels in $(x^{1/3},Q]$. Then
\[
 \EE(x;x^t,Q)=\EE(x;x^t,Q'),\qquad
 R(x;x^t,Q)\le R(x;x^t,Q'),
\]
because $Q'\le Q$. The values of $Q'$ form a finite set.

\smallskip\noindent\emph{Small values.}
Suppose at least $\eta\pi(x)/2$ primes satisfy $f(p)\le x^b$.
In Lemma~\ref{lem:small} use upper exponent $1/3$, which exceeds
$b$. For large $x$, $x^{1/3}/2>x^t$ because $t=1/6$. Thus
\begin{align*}
 R_* &\ge R(x;x^t,x^{1/3})
 \ge\frac{\sum_{x^{1/3}/2<q\le x^{1/3}}\BB_q}{2x\pi(x)}\\
 &\gg\frac{\pi(x)^2 x^{1/3-b}}{2x\pi(x)\log x}
 \gg\frac{x^{1/3-b}}{(\log x)^2}
 =x^{1/6}\frac{x^{1/6000}}{(\log x)^2}.
\end{align*}
Here $1/3-b=(2000-999)/6000=1/6+1/6000$, and
$x^{1/6000}/(\log x)^2\to\infty$. This proves the claim in this case.

\smallskip\noindent\emph{Intermediate prime divisors.}
If the preceding count is smaller than $\eta\pi(x)/2$, the second
alternative holds for at least $\eta\pi(x)/2$ primes. By the first
bound of \eqref{eq:middle},
\[
 \pi(x)\ll\sum_{x^t<q\le x^v}\frac{\sqrt{\DD_q}}q .
\]
For integers $j\ge0$ put $Q_j=2^{-j}x^v$ and let $J$ be the largest
$j$ with $Q_j>x^t$. For $0\le j\le J$ write
$\mathcal I_j=(\max(x^t,Q_j/2),Q_j]$. Since $Q_{j+1}=Q_j/2$ and
$Q_{J+1}\le x^t<Q_J$, these disjoint intervals cover $(x^t,x^v]$
and $x^t<Q_J\le2x^t$.

Fix a block and write $T=Q_j$. If $T\ge x^{1/3}$, the definition
of $R_*$ gives $\EE(x;x^t,T)\le R_*\pi(x)(x+T^3)$. For
$T<x^{1/3}$, nonnegativity of $E_q$ gives
\[
 \EE(x;x^t,T)\le\EE(x;x^t,x^{1/3})
 =2x\pi(x)R(x;x^t,x^{1/3})\le2x\pi(x)R_*.
\]
In either case $\EE(x;x^t,T)\le 2R_*\pi(x)(x+T^3)$. Also,
$\log T\ge t\log x$ and $q>T/2$ on $\mathcal I_j$, so
\[
 \sum_{q\in\mathcal I_j}\frac1{q^2}
 \le\frac{4\pi(T)}{T^2}\ll\frac1{T\log T}
 \ll\frac1{T\log x}.
\]
By Cauchy--Schwarz and \eqref{eq:both} we obtain
\begin{align*}
 \sum_{q\in\mathcal I_j}\frac{\sqrt{\DD_q}}q
 &\le\left(\sum_{q\in\mathcal I_j}\DD_q\right)^{1/2}
       \left(\sum_{q\in\mathcal I_j}\frac1{q^2}\right)^{1/2}\\
 &\ll\left(\frac{\EE(x;x^t,T)}{T\log x}\right)^{1/2}
 \ll\left(\frac{R_*\pi(x)}{\log x}\right)^{1/2}
       \left(\frac{x}{T}+T^2\right)^{1/2}\\
 &\le\left(\frac{R_*\pi(x)}{\log x}\right)^{1/2}
       \left(\sqrt{x/T}+T\right).
\end{align*}
The two terms are geometric progressions in opposite directions.
Summing the first from the smallest $Q_j$ upward and the second
from the largest downward gives
\begin{align*}
 \sum_{j=0}^J\sqrt{x/Q_j}
 &=\sqrt{x/Q_J}\sum_{k=0}^J2^{-k/2}
 \le \frac{x^{(1-t)/2}}{1-2^{-1/2}}
 =\frac{x^{5/12}}{1-2^{-1/2}},\\
 \sum_{j=0}^J Q_j
 &=x^v\sum_{j=0}^J2^{-j}\le2x^{5/12}.
\end{align*}
In particular, both exponents are $5/12$ since $(1-t)/2=v$.
Combining the lower bound on the whole interval with the block
estimates and then squaring yields
\begin{align*}
 \pi(x)&\ll\sum_{j=0}^J\sum_{q\in\mathcal I_j}
               \frac{\sqrt{\DD_q}}q
 \ll\left(\frac{R_*\pi(x)}{\log x}\right)^{1/2}x^{5/12},\\
 \pi(x)^2&\ll \frac{R_*\pi(x)}{\log x}\,x^{5/6}.
\end{align*}
Dividing by $\pi(x)x^{5/6}/\log x$ gives
\[
 R_*\gg\frac{\pi(x)\log x}{x^{5/6}}
 =x^{1/6}\frac{\pi(x)\log x}{x}\gg x^{1/6}.
\]
Both cases use fixed numerical exponents and a fixed positive
proportion. Only the starting value of $x$ depends on the rates in
\eqref{eq:hyp}. Finally, for either lower cutoff $Z$ in
Theorem~\ref{th:main}, the identity
\[
 R(x,Q)-R(x;Z,Q)
 =\frac{\sum_{2<q\le Z} E_q}{(Q^3+x)\pi(x)}\ge0
\]
gives the corresponding assertion for the cumulative sum.
\end{proof}

\subsection{The actual residual indices}\label{sec:base-two}
It remains to verify the density assumption for the primes selected
in \eqref{eq:mn}. A small multiplicative order forces $p$ to divide
a single integer whose logarithm controls the number of such primes.

\begin{proof}[Proof of Corollary~\ref{cor:actual}]
Let $\mathcal O(x)$ be the set of odd primes $p\le x$ outside
$\mathcal P_2(x)$. For $p\in\mathcal O(x)$, the inequality
$i_p>\sqrt x\log x$ gives
\[
 \ord_p(2)=\frac{p-1}{i_p}
 <\frac{p-1}{\sqrt x\log x}
 \le\frac{\sqrt x}{\log x}.
\]
Put $J=\lfloor\sqrt x/\log x\rfloor$ and
$\mathcal C(J)=\prod_{j=1}^J(2^j-1)$. For each such $p$, the integer
$j=\ord_p(2)$ lies in $[1,J]$ and satisfies $2^j\equiv1\pmod p$.
Thus $p\mid \mathcal C(J)$. Since the primes in $\mathcal O(x)$ are distinct,
\[
 \prod_{p\in\mathcal O(x)}p\mid \mathcal C(J),\qquad
 \#\mathcal O(x)\log 2
 \le\sum_{p\in\mathcal O(x)}\log p
 \le\log \mathcal C(J) .
\]
On the other hand,
\[
 \log \mathcal C(J)=\sum_{j=1}^J\log(2^j-1)
 \le(\log 2)\sum_{j=1}^J j
 =(\log 2)\frac{J(J+1)}2 .
\]
Using $J\le\sqrt x/\log x$ and $\pi(x)\sim x/\log x$ gives
\[
 0\le\frac{\#\mathcal O(x)}{\pi(x)}
 \le\frac{J(J+1)}{2\pi(x)}
 \ll\frac{x}{\pi(x)(\log x)^2}
 \ll\frac1{\log x}\longrightarrow0.
\]
Consequently
$\#\mathcal P_2(x)=\pi(x)-1-\#\mathcal O(x)\sim\pi(x)$.
The order of $2$ divides $|\FF_p^\times|=p-1$, so $i_p$ is a
positive divisor of $p-1$. On $\mathcal P_2(x)$ the exceptional
count in \eqref{eq:hyp} is zero by the defining cutoff. This checks
all assumptions of Theorem~\ref{th:main}.

For each choice at $p=q$, the cumulative assertion at the fixed
cutoff now gives
\[
 R(x,x^{1/3})\ge R(x;x^{1/8},x^{1/3})\gg x^{1/8}.
\]
For $\AAx_q=\mathcal P_2(x)$ the left side is exactly the left side of
\eqref{eq:mn} divided by $2x\pi(x)$. Its growth contradicts the
boundedness asserted there. More generally, for any fixed $A\ge0$,
$R(x,x^{1/3})/(\log x)^A\gg x^{1/8}/(\log x)^A\to\infty$.
\end{proof}

The product argument also explains the dependence on the base.
For a fixed integer $g$ with $|g|>1$, omit the finitely many primes
dividing $g$ and put $i_p(g)=(p-1)/\ord_p(g)$ for the others.
If $i_p(g)>\sqrt x\log x$, the same order bound gives
$p\mid\prod_{j=1}^J|g^j-1|$. Since $1\le |g^j-1|\le 2|g|^j$,
\[
 \log\left(\prod_{j=1}^J|g^j-1|\right)
 \le J\log2+\frac{J(J+1)}2\log|g|
 \ll_g\frac{x}{(\log x)^2}.
\]
Division by $\log 2$ again bounds the number discarded, giving
$o(\pi(x))$ exceptional primes for this fixed base.

\subsection{The rank-two scale}
For the subgroup generated by $2$ and $3$, a direct count of primes
where the subgroup is small provides the stronger size bound.
We prove it first, since it will also control large indices in the
splitting-prime estimates.

\begin{lemma}\label{lem:order}
For the subgroup generated by $2$ and $3$ and every $H\ge1$,
\begin{equation}\label{eq:order}
 \sum_{\substack{p>3\\ h_p\le H}}\log p\ll H^{3/2}.
\end{equation}
\end{lemma}
\begin{proof}
Let $k=\lfloor\sqrt H\rfloor$ and fix a prime $p>3$ with $h_p\le H$.
Consider the map
\[
 \{0,\ldots,k\}^2\longrightarrow\langle 2,3\rangle\subseteq\FF_p^\times,
 \qquad (a,b)\longmapsto 2^a3^b\bmod p .
\]
The domain has $(k+1)^2>H\ge h_p$ elements. Two distinct pairs
$(a,b),(a',b')$ have the same image. Since $p\nmid6$, division in
$\FF_p^\times$ gives
\[
 2^{a-a'}3^{b-b'}\equiv1\pmod p.
\]
Write $u=a-a'$ and $w=b-b'$. Then $(u,w)\ne(0,0)$ and
$|u|,|w|\le k$. For an integer $z$ put $z_\pm=\max(\pm z,0)$,
so $z=z_+-z_-$. Multiplying by $2^{u_-}3^{w_-}$ shows that $p$
divides the integer
\[
 D_{u,w}=2^{u_+}3^{w_+}-2^{u_-}3^{w_-}.
\]
If this integer vanished, comparing the exponents of $2$ and $3$
on the two sides would give $u_+=u_-$ and $w_+=w_-$, contrary to
$(u,w)\ne(0,0)$. Both monomials are at most $2^k3^k$, hence
$1\le |D_{u,w}|\le6^k$.

To count all the primes at once form the positive integer
\[
 D(k)=\prod_{\substack{-k\le u,w\le k\\(u,w)\ne(0,0)}}|D_{u,w}|.
\]
Every prime under consideration divides $D(k)$, so there are finitely
many of them and their product divides $D(k)$. The use of differences
of exponents leaves only $(2k+1)^2-1$ factors. It follows that
\begin{align*}
 \sum_{\substack{p>3\\h_p\le H}}\log p
 &\le \log D(k)
 =\sum_{\substack{-k\le u,w\le k\\(u,w)\ne(0,0)}}\log|D_{u,w}|\\
 &\le ((2k+1)^2-1)k\log6
 =(4k^3+4k^2)\log6\le 8(\log6)H^{3/2},
\end{align*}
since $1\le k\le\sqrt H$.
\end{proof}

We now use the smaller cutoff to dispense with the loss from the
upper interval in Lemma~\ref{lem:alternative}. A quadratic polynomial
then suffices to obtain a positive proportion.

\begin{proof}[Proof of Theorem~\ref{th:rank}]
Take $t=21/100$, $v=2/5$, $b=37/200$ and put $W=W_t$. Since
$0\le W\le1$, we have
\[
 (b-W)(1-W)\le
 \begin{cases}
 b & (0\le W\le b),\\
 0 & (b<W\le1).
 \end{cases}
\]
Indeed, below $b$ both factors are nonnegative and at most $b$ and
one, respectively. Above $b$ their signs are opposite or the second
factor vanishes. Since $2t=42/100<1/2$, \eqref{eq:mom} gives
$\Ex[W]=t+o(1)$ and $\Ex[W^2]=3t^2/2+o(1)$. Hence
\begin{align*}
 b\Px\{W\le b\}
 &\ge \Ex[(b-W)(1-W)]\\
 &=b-(1+b)\Ex[W]+\Ex[W^2]\\
 &=\frac{37}{200}-\frac{237}{200}\frac{21}{100}
       +\frac32\left(\frac{21}{100}\right)^2+o(1)\\
 &=\frac{3700-4977+1323}{20000}+o(1)
 =\frac{23}{10000}+o(1).
\end{align*}
The stronger size condition \eqref{eq:smaller} is precisely
$\#\mathcal X(x^v)=o(\pi(x))$, with the exceptional set used in the
proof of Lemma~\ref{lem:alternative}. Its second estimate gives
\[
 \liminf_{x\to\infty}\frac{\#\mathcal G_{t,b,v}}{\pi(x)}
 \ge\liminf_{x\to\infty}\Px\{W\le b\}
 \ge\frac{23}{10000}\frac{200}{37}=\frac{23}{1850}.
\]
We may therefore apply \eqref{eq:min} with $\eta=23/3700$. Since
$v-b=(80-37)/200=43/200$ and $t=42/200$, the ratio of the two
terms of the minimum is $x^{1/200}/(\log x)^2\to\infty$. Thus
\begin{align*}
 \EE(x;x^{21/100},x^{2/5})
 &\gg\pi(x)^2 x^{21/100}\log x
 \asymp \frac{x^{221/100}}{\log x},\\
 \bigl((x^{2/5})^3+x\bigr)\pi(x)
 &=x^{6/5}(1+x^{-1/5})\pi(x)
 \asymp\frac{x^{220/100}}{\log x}.
\end{align*}
Dividing the first bound by the second gives
$R(x;x^{21/100},x^{2/5})\gg x^{(221-220)/100}=x^{1/100}$.

It remains to verify the hypotheses for $f(p)=I_p$. For $p>3$,
Lagrange's theorem gives $h_p\mid p-1$, so $I_p$ is a positive
divisor of $p-1$. Put
$\mathcal F(x)=\{p:3<p\le x,\ I_p>x^{2/5}\}$. Each prime in
$\mathcal F(x)$ satisfies
\[
 h_p=\frac{p-1}{I_p}<\frac{x}{x^{2/5}}=x^{3/5}.
\]
By Lemma~\ref{lem:order} with $H=x^{3/5}$,
\[
 \#\mathcal F(x)\log 5
 \le\sum_{p\in\mathcal F(x)}\log p
 \le\sum_{\substack{p>3\\h_p\le x^{3/5}}}\log p
 \ll (x^{3/5})^{3/2}=x^{9/10}.
\]
Thus $\#\mathcal F(x)/\pi(x)\ll x^{-1/10}\log x\to0$. The full
set of primes $3<p\le x$ has size $\pi(x)-2\sim\pi(x)$, and
\eqref{eq:smaller} holds on it. For the truncated set, observe that
$\sqrt x\log x>x^{2/5}$ for large $x$, so
\[
 \{p:3<p\le x,\ I_p>\sqrt x\log x\}\subseteq\mathcal F(x).
\]
The number retained is between $\pi(x)-2-\#\mathcal F(x)$ and
$\pi(x)-2$. Both bounds are asymptotic to $\pi(x)$, and at most
$\#\mathcal F(x)$ retained primes can violate $I_p\le x^{2/5}$.
This proves \eqref{eq:hyp} and \eqref{eq:smaller} under either cutoff.
\end{proof}

\section{Equal-index pairs and the first projection}\label{sec:collisions}

The lower bounds used the row mean to detect small indices. Here we
measure how much of the row mean comes from pairs with exactly equal
integer indices. We first compare equality with congruence for each
modulus and then show how averaging over moduli improves the error.
The finite calculation at the end uses the same pair counts.

\subsection{An empirical comparison}
Assume only that $n\asymp\pi(x)$ and that $f(p)$ is a positive divisor
of $p-1$ on $\AAx$. For positive integers $m$ define
\[
 \nu_x(m)=\frac1n\#\{p\in\AAx:f(p)=m\},\qquad
 C_x=\sum_{m\ge1}\nu_x(m)^2 .
\]
Choose $p_1,p_2$ independently and uniformly from $\AAx$, allowing
$p_1=p_2$. Write $\Pr$ for probability on these ordered pairs. Since
$\Pr(f(p_1)=m,\ f(p_2)=m)=\nu_x(m)^2$, summation over $m$ gives
$\Pr(f(p_1)=f(p_2))=C_x$. The number of prime moduli in the block
$(Q/2,Q]$, for $Q\ge6$, is $k(Q)=\Pi(Q/2)=\pi(Q)-\pi(Q/2)$.

\begin{prop}\label{prop:collision}
Uniformly for $2<q\le n$ one has
\begin{equation}\label{eq:individual}
 \frac{\BB_q}{n^2}=C_x+
 O\left(\frac{(\log x)^2}{q}+\frac qn\right).
\end{equation}
For $Q\to\infty$, $Q\le n$, the block average satisfies
\begin{equation}\label{eq:average}
 \frac1{k(Q)}\sum_{Q/2<q\le Q}\frac{\BB_q}{n^2}
 =C_x+O\left(\frac{\log x}{Q}+\frac Qn\right).
\end{equation}
If $\nu_x(m)\to\delta_m$ for every fixed $m$, then
$C_x\to\sum_{m\ge1}\delta_m^2$, even when $\sum_m\delta_m<1$.
\end{prop}
\begin{proof}
\emph{From the projection to congruent pairs.}
For $s\in\FF_q$ put
\[
 \rho_q(s)=\sum_{\substack{m\ge1\\m\equiv s\bmod q}}\nu_x(m),
 \qquad
 G_q=\Pr(f(p_1)\equiv f(p_2)\pmod q)=\sum_{s\in\FF_q}\rho_q(s)^2 .
\]
On $\AAx$ the number of primes with residue $s$ is $n\rho_q(s)$.
On $\AAx_q$ the corresponding count is $m_q(s)$ from
Section~\ref{sec:projections}. The ordered pairs lost on passing to
$\AAx_q$ are among all pairs with a deleted prime in either position.
As $n_q$ is $n$ or $n-1$, it follows that
\[
 0\le n^2G_q-\sum_s m_q(s)^2
 \le n^2-n_q^2=(n-n_q)(n+n_q)\le2n .
\]
If $\ep_q=0$, $b_q(s)=m_q(s)$ for every $s$. If $\ep_q=1$, put
$s_0=f(q)\bmod q$. The sole change in the sum of squares is
\[
 \sum_s b_q(s)^2-\sum_s m_q(s)^2
 =(m_q(s_0)-q)^2-m_q(s_0)^2=-2q\,m_q(s_0)+q^2.
\]
Thus, using $q\le n$ and $0\le m_q(s_0)\le n$ when $s_0$ occurs,
\[
 \left|\frac1{n^2}\sum_s b_q(s)^2-G_q\right|
 \le \frac2n+\frac{2q}n+\frac{q^2}{n^2}\ll\frac qn .
\]
Subtracting $G_q$ in \eqref{eq:row} gives the exact identity
\[
 \frac{\BB_q}{n^2}-G_q
 =\frac{q}{q-1}\left(\frac{\sum_s b_q(s)^2}{n^2}-G_q\right)
   +\frac{G_q}{q-1}-\frac{(n_q-q\ep_q)^2}{(q-1)n^2}.
\]
Both $G_q$ and $(n_q-q\ep_q)^2/n^2$ lie in $[0,1]$, since $n_q$
and $q\ep_q$ each lie in $[0,n]$. Using $q/(q-1)\le3/2$ gives
\begin{equation}\label{eq:congruent}
 \BB_q/n^2=G_q+O(1/q+q/n).
\end{equation}

\smallskip\noindent\emph{Unequal values at one modulus.}
The diagonal $a=b$ in the expansion of $G_q$ contributes $C_x$. Thus
\[
 G_q-C_x
 =\sum_{\substack{a,b\ge1\\a\ne b}}\nu_x(a)\nu_x(b)
       \ind_{\{q\mid a-b\}} .
\]
If $q\mid a-b$ and $a\ne b$, then $|a-b|\ge q$, so at least one
of $a,b$ is $\ge q$. To estimate the mass of such values in a residue
class, use the implication $f(p)=m\Rightarrow p=1+jm$ for an integer
$j\ge1$. This gives
\[
 n\nu_x(m)\le\left\lfloor\frac{x-1}{m}\right\rfloor\le\frac xm .
\]
Represent $s$ by an integer in $[0,q-1]$. The integers $m\ge q$
congruent to $s$ are $jq+s$ with $j\ge1$. Since $f(p)\le x$, their
total mass in this class satisfies
\begin{align*}
 \tau_q(s)
 &:=\sum_{\substack{m\ge q\\m\equiv s\bmod q}}\nu_x(m)
 \le\frac xn\sum_{1\le j\le x/q}\frac1{jq+s}\\
 &\le\frac{x}{nq}\sum_{1\le j\le x/q}\frac1j
 \le\frac{x}{nq}\bigl(1+\log(x/q)\bigr)
 \ll\frac{(\log x)^2}{q}.
\end{align*}
The last estimate uses $x/n\ll\log x$. Assigning the large value
first to the first position and then to the second gives an upper
bound even if both positions qualify. Independence yields
\begin{align*}
 0\le G_q-C_x
 &\le\sum_{s\in\FF_q}\big(\tau_q(s)\rho_q(s)+\rho_q(s)\tau_q(s)\big)\\
 &\le2\max_s\tau_q(s)\sum_{s\in\FF_q}\rho_q(s)
 \ll\frac{(\log x)^2}{q},
\end{align*}
since the last sum equals one. Adding the error in
\eqref{eq:congruent} proves \eqref{eq:individual}.

\smallskip\noindent\emph{Averaging over the prime moduli.}
For a positive integer $d$ let $\omega_Q(d)$ count its distinct prime
divisors in $(Q/2,Q]$. Their product divides $d$, so for $1\le d\le x$,
\[
 (Q/2)^{\omega_Q(d)}
 \le\prod_{\substack{Q/2<q\le Q\\q\mid d}}q
 \le d\le x,\qquad
 \omega_Q(d)\le\frac{\log x}{\log(Q/2)} .
\]
For $d=1$ the product is empty and equals one. Each pair of unequal
values in the support of $\nu_x$ has $1\le|a-b|\le x$. Summing first
over such pairs gives
\begin{align*}
 \frac1{k(Q)}\sum_{Q/2<q\le Q}(G_q-C_x)
 &=\sum_{\substack{a,b\ge1\\a\ne b}}
      \nu_x(a)\nu_x(b)\frac{\omega_Q(|a-b|)}{k(Q)}\\
 &\le (1-C_x)\frac{\log x}{k(Q)\log(Q/2)}
 \ll\frac{\log x}{Q}.
\end{align*}
Indeed, the prime number theorem and
$\log(Q/2)/\log Q\to1$ give
\[
 k(Q)=\frac{Q}{\log Q}
  \left(1-\frac{\log Q}{2\log(Q/2)}+o(1)\right)
 \sim\frac{Q}{2\log Q}.
\]
The remaining errors in \eqref{eq:congruent} have mean bounded by
an absolute constant times
\[
 \frac1{k(Q)}\sum_{Q/2<q\le Q}\left(\frac1q+\frac qn\right)
 \le \frac2Q+\frac Qn .
\]
This proves \eqref{eq:average}. The only property of $f$ used in the
block estimate is $1\le f(p)\le x$.

\smallskip\noindent\emph{The limit of the equal-index probability.}
We need a uniform bound on the tail of the sum of squares.
For $2\le m\le\sqrt x$ we have $f(p)=m\Rightarrow p\equiv1\pmod m$.
By \eqref{eq:bt}, $\log(x/m)\ge\frac12\log x$ and $n\asymp x/\log x$,
\[
 \nu_x(m)\le\frac{\pi(x;m,1)}n
 \le\frac{2x}{n\ph(m)\log(x/m)}
 \le\frac{4x}{n\ph(m)\log x}\ll\frac1{\ph(m)} .
\]
For a prime $r$ and integer $j\ge1$,
\[
 \frac{\ph(r^j)}{\sqrt{r^j}}=r^{j/2-1}(r-1).
\]
This is at least one when $j\ge2$. When $j=1$ and $r\ge3$,
$(r-1)^2-r=r(r-3)+1>0$, and for $r=2$ the ratio is $1/\sqrt2$.
Multiplying over the distinct prime powers in $m$ shows that
$\ph(m)\ge\sqrt{m/2}$, since at most one factor can be smaller
than one. For $m>\sqrt x$, use instead
\[
 \nu_x(m)\le\frac{x}{mn}\le\frac{\sqrt x}{n}
 \ll\frac{\log x}{\sqrt x}.
\]
Thus for $K\ge2$, since $\sum_{m>K}\nu_x(m)\le1$,
\begin{equation}\label{eq:squaretail}
 \sum_{m>K}\nu_x(m)^2\le\sup_{m>K}\nu_x(m)
 \ll K^{-1/2}+\frac{\log x}{\sqrt x}.
\end{equation}
Assume now that each $\nu_x(m)$ has a limit $\delta_m$. For fixed $K$,
$\sum_{m\le K}\delta_m=\lim_x\sum_{m\le K}\nu_x(m)\le1$ and
$0\le\delta_m^2\le\delta_m$. The series of squares therefore converges.
For any $K$,
\begin{align*}
 \left|C_x-\sum_{m\ge1}\delta_m^2\right|
 &\le\sum_{m\le K}\left|\nu_x(m)^2-\delta_m^2\right|
    +\sum_{m>K}\nu_x(m)^2+\sum_{m>K}\delta_m^2 .
\end{align*}
The first sum tends to zero for fixed $K$. By \eqref{eq:squaretail}
the upper limit of the second sum is $O(K^{-1/2})$. Letting $K$
increase now sends both remaining bounds to zero, as required.
\end{proof}

The block average can now be tested by looking at a fixed set of small
integer values, without assuming that an exact-index law exists.

\begin{cor}\label{cor:block}
Suppose $Q/\log x\to\infty$ and $Q=o(n)$. The block mean in
\eqref{eq:average} has a positive lower limit if and only if
$\liminf_{x\to\infty}\sum_{m\le K}\nu_x(m)>0$ for some fixed
integer $K$.
\end{cor}
\begin{proof}
The assumptions imply $(\log x)/Q+Q/n\to0$. Hence \eqref{eq:average}
identifies the lower limit of the block mean with $\liminf_x C_x$.
If $\gamma=\liminf_x C_x>0$, choose $K$ large enough that the
upper limit of the left side of \eqref{eq:squaretail} is below
$\gamma/2$. Since $\nu_x(m)\ge\nu_x(m)^2$,
\begin{align*}
 \liminf_{x\to\infty}\sum_{m\le K}\nu_x(m)
 &\ge\liminf_{x\to\infty}\left(C_x-\sum_{m>K}\nu_x(m)^2\right)\\
 &\ge\gamma-\limsup_{x\to\infty}\sum_{m>K}\nu_x(m)^2
 \ge \gamma/2 .
\end{align*}
Conversely, if $\eta=\liminf_x\sum_{m\le K}\nu_x(m)>0$, then
Cauchy--Schwarz gives
\[
 \left(\sum_{m\le K}\nu_x(m)\right)^2
 \le K\sum_{m\le K}\nu_x(m)^2\le K C_x ,
 \qquad \liminf_{x\to\infty}C_x\ge\eta^2/K>0 .
\]
This proves both implications.
\end{proof}

For a number field, GRH denotes the generalized Riemann hypothesis
that every nontrivial zero of its Dedekind zeta function has real
part $1/2$. A density theorem for primitive roots now gives a stronger
block estimate under an additional hypothesis.

\room[9]
\begin{cor}\label{cor:hooley}
Take $\AAx=\mathcal P_2(x)$, $f(p)=i_p$ and $Q=x^{1/3}$.
Assume GRH for $K_m=\QQ(\zeta_m,2^{1/m})$ for every squarefree
positive integer $m$. Then
\[
 R(x;Q/2,Q)\gg\frac{x^{1/3}}{(\log x)^2}.
\]
\end{cor}
\begin{proof}
Under these hypotheses Hooley's theorem \cite{Hooley} gives a positive
density $\delta$ of primes for which $2$ is a primitive root.
All such primes pass the index cutoff. Since $n\sim\pi(x)$ by
Corollary~\ref{cor:actual} and its proof,
\[
 \nu_x(1)=\frac{\#\{2<p\le x:\ord_p(2)=p-1\}}{n}
 =(\delta+o(1))\frac{\pi(x)}{n}\longrightarrow\delta>0 .
\]
For $Q=x^{1/3}$ one has $Q/\log x\to\infty$ and
$Q/n\asymp x^{-2/3}\log x\to0$. Corollary~\ref{cor:block} with
$K=1$ applies. More precisely, $C_x\ge\nu_x(1)^2$, so
\[
 \liminf_{x\to\infty}
 \frac{1}{k(Q)}\sum_{Q/2<q\le Q}\frac{\BB_q}{n^2}
 =\liminf_{x\to\infty} C_x\ge\delta^2 .
\]
For large $x$ the mean is therefore at least $\delta^2/2$.
Using $k(Q)\sim Q/(2\log Q)$, we get
\begin{align*}
 R(x;Q/2,Q)
 &\ge\frac{\sum_{Q/2<q\le Q}\BB_q}{2x\pi(x)}
 \gg\frac{k(Q)n^2}{2x\pi(x)}\\
 &\asymp\frac{x^{1/3}}{\log x}\frac{\pi(x)}x
 \asymp\frac{x^{1/3}}{(\log x)^2}.\qedhere
\end{align*}
\end{proof}
The hypothesis in Corollary~\ref{cor:hooley} is used only for this
refinement. The block estimate in Proposition~\ref{prop:short}
and the bounds in Theorem~\ref{th:main} are unconditional.

\subsection{A single growing modulus}
The error in \eqref{eq:individual} can be large for slowly growing
$q$. When the limiting frequencies have total mass one, truncating
the indices before reducing them modulo $q$ removes that restriction.

\begin{cor}\label{cor:tight}
Suppose the frequencies have limits $\delta_m$ with $\sum_m\delta_m=1$.
Then for any $q\to\infty$ with $q=o(n)$,
\begin{equation}\label{eq:tight}
 \BB_q/n^2\ \longrightarrow\ \sum_{m\ge1}\delta_m^2>0 .
\end{equation}
\end{cor}
\begin{proof}
Fix a positive integer $K$ and take $x$ large enough that $q>K$.
If $1\le a,b\le K$ and $a\equiv b\pmod q$, then
$|a-b|\le K-1<q$, forcing $a=b$. Hence every pair counted by
$G_q-C_x$ has at least one index exceeding $K$. A union bound gives
\begin{align*}
 0\le G_q-C_x
 &\le\Pr(f(p_1)>K)+\Pr(f(p_2)>K)\\
 &=2\left(1-\sum_{m\le K}\nu_x(m)\right).
\end{align*}
Using \eqref{eq:congruent} and the two hypotheses on $q$ now gives
\[
 \limsup_{x\to\infty}\left|\frac{\BB_q}{n^2}-C_x\right|
 \le 2\left(1-\sum_{m\le K}\delta_m\right).
\]
The right side tends to zero as $K\to\infty$ because
$\sum_m\delta_m=1$. By Proposition~\ref{prop:collision},
$C_x\to\sum_m\delta_m^2$. At least one $\delta_m$ is positive,
so the limiting sum of squares is positive.
\end{proof}

The splitting problem in Section~\ref{sec:splitting} restricts $p$ to a
fixed relative interval. The next result separates the size of the row
projection there from the question about the divisibility projection.

\room[12]
\begin{cor}\label{cor:interval}
Fix $0<\alpha<\beta$. Let $f$ assign a positive divisor $f(p)$ of $p-1$
to each prime outside a finite set, independently of $x$. Suppose that the frequencies of
each value $m$ among primes up to $y$ tend to $\delta_m$ as $y\to\infty$.
Let $\AAx$ consist of the primes in $(\alpha x,\beta x]$ after deleting
$o(\pi(x))$ primes, including any outside the domain of $f$.
Then $\nu_x(m)\to\delta_m$ for each fixed $m$. If $\sum_m\delta_m=1$,
put $C_\infty=\sum_m\delta_m^2$. At $Q=x^{2/5}$ we have
\[
 \sum_{Q/2<q\le Q}\BB_q
 \sim \frac54(\beta-\alpha)^2 C_\infty
            \frac{x^{12/5}}{(\log x)^3}.
\]
\end{cor}
\begin{proof}
We first verify that the comparison estimates still apply. For
$n\asymp_{\alpha,\beta}\pi(x)$, use $y=\beta x$ as the upper
limit in Proposition~\ref{prop:collision} and
Corollaries~\ref{cor:block} and~\ref{cor:tight}. The prime number theorem gives
\[
 \pi(y)\sim\frac{\beta x}{\log x}\sim\beta\pi(x),\qquad
 \log y=\log x+\log\beta,\qquad
 \frac{\log y}{\sqrt y}=\frac{\log x+\log\beta}{\sqrt\beta\sqrt x}.
\]
Thus $n\asymp_{\alpha,\beta}\pi(y)$, and the three error terms
in \eqref{eq:individual}, \eqref{eq:average} and \eqref{eq:squaretail}
have the stated orders in $x$, with constants allowed to depend on the
endpoints.

Let $A_m(y)$ count the primes at most $y$ in the domain of $f$ with
$f(p)=m$. By hypothesis $A_m(y)=\delta_m\pi(y)+o(\pi(y))$.
With $\Pi_{\alpha,\beta}(x)=\pi(\beta x)-\pi(\alpha x)$, subtraction yields
\begin{align*}
 \Pi_{\alpha,\beta}(x)&=(\beta-\alpha+o(1))\frac{x}{\log x},\\
 A_m(\beta x)-A_m(\alpha x)
 &=\delta_m\Pi_{\alpha,\beta}(x)+o(\pi(\beta x))+o(\pi(\alpha x))\\
 &=\delta_m\Pi_{\alpha,\beta}(x)+o(\Pi_{\alpha,\beta}(x)).
\end{align*}
If $u(x)=o(\pi(x))$ primes are missing from the interval, including
any excluded from the domain, let $v_m(x)\le u(x)$ count the missing
primes with value $m$. As $u(x)/\Pi_{\alpha,\beta}(x)\to0$, we obtain
\[
 \nu_x(m)=
 \frac{\delta_m\Pi_{\alpha,\beta}(x)+o(\Pi_{\alpha,\beta}(x))-v_m(x)}{\Pi_{\alpha,\beta}(x)-u(x)}
 =\frac{\delta_m+o(1)}{1-o(1)}\longrightarrow\delta_m .
\]

In particular $n=\Pi_{\alpha,\beta}(x)-u(x)\sim(\beta-\alpha)x/\log x$.
Suppose now that the limiting masses sum to one. Then some
$\delta_m>0$, so $C_\infty>0$. Proposition~\ref{prop:collision}
gives $C_x\to C_\infty$. For $Q=x^{2/5}$, we have $Q<n$ eventually,
and the error in \eqref{eq:average} is
$O_{\alpha,\beta}(x^{-2/5}\log x+x^{-3/5}\log x)=o(1)$.
The prime number theorem gives
\[
 k(Q)=\pi(Q)-\pi(Q/2)
 \sim\frac{Q}{2\log Q}
 =\frac54\frac{x^{2/5}}{\log x}.
\]
Multiplying the mean in \eqref{eq:average} by $k(Q)n^2$ yields
\begin{align*}
 \sum_{Q/2<q\le Q}\BB_q
 &=\big(C_\infty+o(1)\big)k(Q)n^2\\
 &\sim C_\infty\frac{5x^{2/5}}{4\log x}
            \frac{(\beta-\alpha)^2 x^2}{(\log x)^2}.
\end{align*}
Since $2+2/5=12/5$, this proves the assertion.
\end{proof}

For $f(p)=I_p$ the hypotheses on the limiting masses follow from
Proposition~\ref{prop:law} under the assumptions of
Section~\ref{sec:endpoint}. Corollary~\ref{cor:interval} then gives
\[
 \sum_{Q/2<q\le Q}E_q\ge\sum_{Q/2<q\le Q}\BB_q
 \gg_{\alpha,\beta}\frac{x^{12/5}}{(\log x)^3}.
\]
This lower bound concerns the full energy, whereas the test in
Section~\ref{sec:splitting} uses only $\DD_q$.

\subsection{A finite calculation for the index of two}\label{sec:data}
The preceding results describe limits. At finite $x$ the corrected
row counts can instead be evaluated exactly, including the diagonal
prime $p=q$. The table compares these counts with the equal-index
probability for the very same prime set.

Take $\AAx=\mathcal P_2(x)$, $f(p)=i_p$, $\AAx_q=\AAx$ and
$Q=\lfloor x^{1/3}\rfloor$. To specify the averaging range exactly, put
\[
 \overline B=\frac{\sum_{2<q\le Q}\BB_q}{(\pi(Q)-1)n^2},
 \qquad R_B=\frac{\sum_{2<q\le Q}\BB_q}{(Q^3+x)\pi(x)}.
\]
Both sums include every odd prime through $Q$. The exact $R_B$ is
at most $R(x,Q)$ by \eqref{eq:both}. The entries in the last three
columns are rounded to the nearest multiple of $10^{-6}$, with ties
rounded to the even last digit.

\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$x$&$Q$&$n$&$C_x$&$\overline B$&$R_B$\\
\midrule
$10^4$&21&$1\,228$&0.239131&0.162591&0.072504\\
$10^5$&46&$9\,591$&0.233453&0.185685&0.117310\\
$10^6$&100&$78\,495$&0.230326&0.200009&0.188390\\
$10^7$&215&$664\,572$&0.230013&0.211836&0.324792\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Two ways to compute the index.}
For a fixed odd prime $p$ put $o_p=\ord_p(2)$. For each prime
$r\mid p-1$ and $1\le j\le v_r(p-1)$, we have
\begin{align*}
 2^{(p-1)/r^j}\equiv1\pmod p
 &\quad\Longleftrightarrow\quad o_p\mid(p-1)/r^j\\
 &\quad\Longleftrightarrow\quad r^j o_p\mid p-1
 \quad\Longleftrightarrow\quad r^j\mid i_p.
\end{align*}
Thus the number of successful tests for $r$ is $v_r(i_p)$ and
\[
 i_p=\prod_{\substack{r\mid p-1\\r\ {\rm prime}}}
 r^{\sum_{j=1}^{v_r(p-1)}
   \ind_{\{2^{(p-1)/r^j}\equiv1\bmod p\}}}.
\]
For a given $r^j$ one can process all candidate primes in the arithmetic
progression $p\equiv1\pmod{r^j}$. For odd $r$, the two conditions
$2\mid p-1$ and $r^j\mid p-1$ combine to give $p\equiv1\pmod{2r^j}$,
since $\gcd(2,r^j)=1$.

The second method starts with $d=p-1$ and visits each distinct prime
factor $r$ of $p-1$. While $r\mid d$ and $2^{d/r}\equiv1\pmod p$,
replace $d$ by $d/r$. Initially $o_p\mid d$, and at each step
\[
 o_p\mid d/r
 \quad\Longleftrightarrow\quad
 v_r(d)>v_r(o_p)
 \qquad(r\mid d,\ o_p\mid d).
\]
Indeed, division by $r$ decreases only the $r$-adic exponent by one.
After processing $r$ we have $v_r(d)=v_r(o_p)$, and subsequent divisions
by other primes preserve this equality. At termination $d$ and $o_p$
are divisors of $p-1$ with identical exponents at every prime factor.
Thus $d=o_p$, giving the independent value $(p-1)/d$ for $i_p$.
The two methods agreed on all $\pi(10^7)-1=664\,578$ odd primes.

\smallskip\noindent\emph{Certification of the cutoffs.}
Write $x=10^a$ with $a\in\{4,5,6,7\}$. For $0<z<1$ define
\[
 L(z)=2\sum_{j=0}^{15}\frac{z^{2j+1}}{2j+1},
 \qquad T(z)=\frac{2z^{33}}{33(1-z^2)}.
\]
Integrating the geometric series for $2/(1-z^2)$ from zero to $z$
and bounding the omitted denominators by $2j+1\ge33$ gives
\[
 0<\log\frac{1+z}{1-z}-L(z)
 =2\sum_{j\ge16}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{33}}{33}\sum_{j\ge0}z^{2j}=T(z).
\]
The logarithms at $z=1/3$ and $z=1/9$ are $\log2$ and $\log(5/4)$.
Since $10=2^3(5/4)$, set
\[
 \ell=3L(1/3)+L(1/9),\qquad
 u=\ell+3T(1/3)+T(1/9).
\]
Then $a\ell<\log x\le au$. Direct rational evaluation gives the
same integer for $\lfloor x(a\ell)^2\rfloor$ and $\lfloor x(au)^2\rfloor$
at each $a$. In increasing order of $a$, these integers are
\[
 848\,303,\quad 13\,254\,745,\quad 190\,868\,331,\quad
 2\,597\,930\,074 .
\]
Taking the integer square root of each gives the respective cutoffs
$921$, $3640$, $13\,815$ and $50\,969$. For example,
$921^2\le848\,303<922^2$ certifies the first cutoff.
The listed values of $Q$ satisfy $Q^3\le x<(Q+1)^3$.
Among the odd primes up to the four limits, the counts above the
index cutoff are respectively $0,0,2,6$. Consequently the sample sizes
are $\pi(x)-1$ minus these counts.

\smallskip\noindent\emph{From the indices to the three columns.}
Put $a_m=\#\{p\in\mathcal P_2(x):i_p=m\}$. For the retained sample,
\[
 n=\sum_{m\ge1}a_m,\qquad
 C_x=\frac{\sum_{m\ge1}a_m^2}{n^2},\qquad
 m_q(s)=\sum_{\substack{m\ge1\\m\equiv s\bmod q}}a_m .
\]
Every odd prime $q\le Q$ belongs to the sample, since
$i_q\le q-1<x^{1/3}<\sqrt{x}\log x$ for these $x$. Thus $n_q=n$,
$\ep_q=1$, and $b_q(s)=m_q(s)-q\ind_{\{s\equiv i_q\bmod q\}}$.
As $\sum_s b_q(s)=n-q$, expanding squares gives
\begin{align*}
 \sum_{0\le s<t<q}(b_q(s)-b_q(t))^2
 &=(q-1)\sum_s b_q(s)^2-2\sum_{0\le s<t<q}b_q(s)b_q(t)\\
 &=q\sum_s b_q(s)^2-\left(\sum_s b_q(s)\right)^2\\
 &=q\sum_s b_q(s)^2-(n-q)^2=(q-1)\BB_q .
\end{align*}
The two integer expressions for $(q-1)\BB_q$ agree in all
$7+13+24+46=90$ cases. The summation over $q$ uses rational values.

For example, at $x=10^4$ and $q=3$ the counts in residues $0,1,2$
are $(200,590,438)$. Since $i_3=1$, the corrected counts are
$(200,587,438)$. Hence
\[
 \BB_3=\frac{3(200^2+587^2+438^2)-(1228-3)^2}{2}=114\,307 .
\]
For the same $x$ one obtains $\sum_m a_m^2=360\,606$ and
$\sum_{2<q\le21}\BB_q=205\,954\,651/120$. The first row therefore uses
\[
 C_x=\frac{360\,606}{1228^2},\qquad
 \overline B=\frac{205\,954\,651}{120\cdot7\cdot1228^2},\qquad
 R_B=\frac{205\,954\,651}{120(21^3+10^4)\cdot1229}.
\]
In the last denominator $\pi(10^4)=1229$ includes the prime $2$,
as required by \eqref{eq:ratio}.

\section{A scalar test for simultaneous power residues}\label{sec:splitting}

For the index $I_p=(p-1)/h_p$ of the subgroup generated by $2$ and $3$,
the condition $q\mid I_p$ in the second projection has two useful
consequences. It forces both generators to be $q$th powers modulo $p$,
and it bounds the subgroup order by $(p-1)/q$. We use the first
consequence to bound the contribution of an individual $q$ and the
second to control the sum over a block of prime levels.

\subsection{Counting primes that split}
For integers $m\ge1$ we enlarge the field $K_m$ of
Section~\ref{sec:character} by adjoining a second radical. The two
splitting fields are
\[
 K_m=\QQ(\zeta_m,2^{1/m}),\qquad
 J_m=\QQ(\zeta_m,2^{1/m},3^{1/m}),
\]
where $\zeta_m=\exp(2\pi\mathrm i/m)$ and the radicals are positive
real roots. Write $\mathcal H_2$ for GRH for the Dedekind zeta
functions of $K_m$ for all $m\ge2$, and $\mathcal H_{2,\mathrm{pr}}$
for its restriction to odd prime $m$. We specify the levels used in
each estimate below.

For $p>3$ write $(\FF_p^\times)^m=\{u^m:u\in\FF_p^\times\}$. If
$E$ is a number field, denote its ring of integers by $\mathcal O_E$.
We say that $p$ splits completely in $E$ if $p\mathcal O_E$ is a
product of $[E:\QQ]$ distinct prime ideals, each with residue field
$\FF_p$.

\begin{lemma}\label{lem:split}
For $m\ge1$ and $p>3$ with $p\nmid m$,
\begin{equation}\label{eq:split}
 m\mid I_p
 \quad\Longleftrightarrow\quad
 \bigl(p\equiv1\pmod m,\ 2,3\in(\FF_p^\times)^m\bigr)
 \quad\Longleftrightarrow\quad
 p\text{ splits completely in }J_m .
\end{equation}
\end{lemma}
\begin{proof}
For $m=1$ all three conditions hold, since $J_1=\QQ$. Suppose $m\ge2$.
Choose a generator $g$ of $\FF_p^\times$ and let $u_2,u_3$ be integers
with $g^{u_2}=2$ and $g^{u_3}=3$ in this group. Put
$d=\gcd(p-1,u_2,u_3)$. Each generator is a power of $g^d$. Conversely,
B\'ezout's identity gives integers $a_0,a_2,a_3$ such that
\[
 d=a_0(p-1)+a_2u_2+a_3u_3,\qquad
 g^d=(g^{p-1})^{a_0}2^{a_2}3^{a_3}=2^{a_2}3^{a_3}.
\]
It follows that
\[
 \langle2,3\rangle=\langle g^d\rangle,\qquad
 h_p=\frac{p-1}{d},\qquad I_p=d .
\]
Thus $m\mid I_p$ means $m\mid p-1$, $m\mid u_2$ and $m\mid u_3$.
When $m\mid p-1$, the congruence $mj\equiv u\pmod{p-1}$ has a
solution $j$ exactly when $m\mid u$. Applying this to $u_2,u_3$
proves the first equivalence.

For the next step consider the polynomial
$B_m(T)=(T^m-2)(T^m-3)$. If $m\mid p-1$, then
$\omega=g^{(p-1)/m}$ has order $m$. Given $v_2,v_3\in\FF_p^\times$
with $v_2^m=2$ and $v_3^m=3$, we obtain the factorization
\[
 B_m(T)=\prod_{a\in\{2,3\}}\prod_{j=0}^{m-1}(T-v_a\omega^j)
 \qquad\text{in }\FF_p[T].
\]
The two factors $T^m-a$ have no common root because they differ by
one. Each has distinct roots modulo $p$, since $p\nmid6m$ and
$mT^{m-1}$ is nonzero at each root. Conversely, if $B_m$ splits
modulo $p$, both $2$ and $3$ are $m$th powers. Dividing all the
roots of $T^m-2$ by any one of them produces $m$ distinct elements
of $\FF_p^\times$ satisfying $u^m=1$. These form a subgroup of
order $m$, so $m\mid p-1$.

The splitting field of $B_m$ over $\QQ$ is $J_m$, since ratios of its
roots above $2$ include $\zeta_m$. Fix a prime ideal $\mathfrak P$ of
$\mathcal O_{J_m}$ above $p$ and write $\bar u$ for reduction modulo
$\mathfrak P$. All roots of $B_m$ are integral. Their reductions are
pairwise distinct by the separability just proved. An inertia element
$\sigma$ acts trivially on the residue field, so for each root $u$,
\[
 \overline{\sigma(u)}=\bar u
 \quad\Longrightarrow\quad \sigma(u)=u.
\]
The roots generate $J_m$, whence the inertia group is trivial and $p$
is unramified. The Frobenius automorphism $\sigma_{\mathfrak P}$
therefore satisfies
\[
 \sigma_{\mathfrak P}(u)=u
 \quad\Longleftrightarrow\quad
 \bar u^{\,p}=\bar u
 \quad\Longleftrightarrow\quad
 \bar u\in\FF_p
\]
for each root. In particular, $\sigma_{\mathfrak P}$ is the identity
exactly when $B_m$ splits modulo $p$. In an unramified Galois
extension the residue degree equals the order of Frobenius. If
this degree is $f_{\mathfrak P}$, the number of primes above $p$ is
$[J_m:\QQ]/f_{\mathfrak P}$. Thus trivial Frobenius is equivalent to
complete splitting, as required.
\end{proof}

When $p\mid m$, the divisibility $m\mid I_p$ is impossible because
$I_p\mid p-1$. Accordingly every prime counted below satisfies the
hypotheses of Lemma~\ref{lem:split}. Complete splitting in $J_m$
implies complete splitting in $K_m$: the restriction of the identity
Frobenius to $K_m$ is the identity. This implication allows us to use
an upper bound involving just one radical.

\room[10]
\begin{lemma}\label{lem:single}
For real $X\ge3$, fixed $0<\alpha<\beta$ and integer $m\ge1$ put
\[
 T_m(X;\alpha,\beta)=\#\{p>3:\alpha X<p\le\beta X,\ m\mid I_p\}.
\]
For $2\le m\le\beta X$, assuming GRH for the Dedekind zeta function of
$K_m$ alone, we have, uniformly for sufficiently large $X$,
\begin{equation}\label{eq:single}
 T_m(X;\alpha,\beta)\ll_{\alpha,\beta}\frac{X}{m\ph(m)\log X}+\sqrt X .
\end{equation}
\end{lemma}
\begin{proof}
We first bound the degree and the discriminant with absolute
constants. These two estimates are unconditional.

\smallskip\noindent\emph{The degree.}
Put $F=\QQ(\zeta_m)$, $\theta=2^{1/m}$, $e=[K_m:F]$ and
$D_m=[K_m:\QQ]=e\ph(m)$. Since all the roots $\zeta_m^j\theta$
of $T^m-2$ lie in $K_m=F(\theta)$, the extension $K_m/F$ is Galois.
For $\sigma\in\operatorname{Gal}(K_m/F)$ let
$\rho(\sigma)=\sigma(\theta)/\theta$. We have
\[
 \rho(\sigma)^m=\frac{\sigma(2)}{2}=1,\qquad
 \rho(\sigma\tau)
 =\frac{\sigma(\rho(\tau)\theta)}{\theta}
 =\rho(\tau)\rho(\sigma),
\]
because $\rho(\tau)\in\langle\zeta_m\rangle\subset F$. If
$\rho(\sigma)=1$, then $\sigma$ fixes $\theta$ and $F$, so
$\sigma=1$. The image of $\rho$ is consequently a subgroup of order
$e$ in a cyclic group of order $m$. It follows that $e\mid m$ and
\[
 \sigma(\theta^e)=\rho(\sigma)^e\theta^e=\theta^e
 \quad\text{for every }\sigma\in\operatorname{Gal}(K_m/F).
\]
Hence $\theta^e=2^{1/d}\in F$, with $d=m/e$. If $d\ge3$, the
polynomial $T^d-2$ is irreducible over $\QQ$ by Eisenstein's
criterion at $2$, and its root $\zeta_d 2^{1/d}$ is nonreal.
The real field $\QQ(2^{1/d})$ would therefore be a nonnormal subfield
of $F$. This is impossible, since $\operatorname{Gal}(F/\QQ)$ is
abelian and all its subgroups are normal. Thus $d\le2$, and
\[
 \frac{m\ph(m)}{2}\le D_m=e\ph(m)\le m\ph(m)\le m^2 .
\]

\smallskip\noindent\emph{The discriminant.}
Write $\Delta_{K_m}$ for the absolute value of the field discriminant.
The powers $1,\zeta_m,\ldots,\zeta_m^{\ph(m)-1}$ form a $\QQ$-basis
of $F$, and $1,\theta,\ldots,\theta^{e-1}$ form an $F$-basis of $K_m$.
Their products
\[
 b_{ij}=\zeta_m^i\theta^j,\qquad
 0\le i<\ph(m),\quad 0\le j<e,
\]
form a $\QQ$-basis of $K_m$ consisting of algebraic integers. Let
$\mathcal L$ be their $\mathbb Z$-span and let $M$ be the square matrix
with rows indexed by embeddings $\sigma:K_m\hookrightarrow\mathbb C$
and columns by $(i,j)$, with entry $\sigma(b_{ij})$. Expressing
the $b_{ij}$ in an integral basis gives an integer change-of-basis
matrix of determinant $\pm[\mathcal O_{K_m}:\mathcal L]$. Taking
absolute values of the squared embedding determinants gives
\[
 \Delta_{K_m}\le
 [\mathcal O_{K_m}:\mathcal L]^2\Delta_{K_m}=|\det M|^2 .
\]
For every $\sigma$, $|\sigma(\zeta_m)|=1$ and
$|\sigma(\theta)|=2^{1/m}$. The squared Euclidean norm of the column
$(i,j)$ is therefore $D_m2^{2j/m}$. Hadamard's inequality yields
\begin{align*}
 |\det M|^2
 &\le\prod_{i=0}^{\ph(m)-1}\prod_{j=0}^{e-1}D_m2^{2j/m}
 =D_m^{D_m}\,2^{\ph(m)e(e-1)/m}\\
 &=D_m^{D_m}\,2^{D_m(e-1)/m}\le(2D_m)^{D_m}.
\end{align*}
Here $(e-1)/m\le1$ because $e\mid m$. Taking logarithms and using
$D_m\le m^2$ gives the uniform bound
\[
 \log\Delta_{K_m}\le D_m\log(2D_m)
 \le D_m\log(2m^2)\le2D_m\log(2m).
\]

\smallskip\noindent\emph{From prime ideals to rational primes.}
For a nonzero integral ideal $\mathfrak a$ of $K_m$ write
$\Nm\mathfrak a=\#(\mathcal O_{K_m}/\mathfrak a)$. Define
$\Lambda_{K_m}(\mathfrak p^j)=\log\Nm\mathfrak p$ for prime ideals
$\mathfrak p$ and integers $j\ge1$, and set $\Lambda_{K_m}$ equal to
zero on the other ideals. For $u_+=\max(u,0)$ put
\[
 \Psi_m(y)=\sum_{\mathfrak a}\Lambda_{K_m}(\mathfrak a)
                   (y-\Nm\mathfrak a)_+ .
\]
Under the GRH assumption of the lemma, the first smoothed estimate
of Greni\'e and Molteni \cite[Theorem~1.1]{GM} gives, for $y\ge3$,
\[
 \left|\Psi_m(y)-\frac{y^2}{2}\right|
 \ll y^{3/2}\big(\log\Delta_{K_m}+D_m\big)+D_m y\log y .
\]
The implied constant is absolute. In this form the terms of size
$O((y+1)(\log\Delta_{K_m}+D_m))$ in the explicit estimate have been
absorbed into the first error term. The field is different from $\QQ$
since $T^m-2$ is Eisenstein over $\QQ$ for $m\ge2$.

Take $y=2\beta X$. For $X$ sufficiently large in terms of $\alpha,\beta$
we have $y\ge3$ and $\log(\alpha X)\ge\tfrac12\log X$. Each prime
counted by $T_m(X;\alpha,\beta)$ splits completely in $K_m$. It
contributes $D_m$ distinct prime ideals of norm $p$ to the sum, with
\[
 \sum_{\mathfrak p\mid p}\Lambda_{K_m}(\mathfrak p)
                    (2\beta X-\Nm\mathfrak p)_+
 =D_m(2\beta X-p)\log p
 \ge \tfrac12 D_m\beta X\log X .
\]
All other summands are nonnegative, so the degree and discriminant
estimates give
\begin{align*}
 \tfrac12D_m\beta X\log X\,T_m(X;\alpha,\beta)
 &\le \Psi_m(2\beta X)\\
 &\ll_\beta X^2+X^{3/2}D_m\log(2m)+D_m X\log X.
\end{align*}
Division by $D_m X\log X$ gives
\begin{align*}
 T_m(X;\alpha,\beta)
 &\ll_{\alpha,\beta}
   \frac{X}{D_m\log X}+\sqrt X\,\frac{\log(2m)}{\log X}+1\\
 &\ll_{\alpha,\beta}
   \frac{X}{m\ph(m)\log X}+\sqrt X .
\end{align*}
Indeed $D_m^{-1}\le2/(m\ph(m))$ and
$\log(2m)/\log X\le1+\log(2\beta)/\log X=O_\beta(1)$ for
$2\le m\le\beta X$. This proves \eqref{eq:single}.
\end{proof}

\subsection{The critical range of prime levels}
To see the origin of the exponent $2/5$, compare the small-order
estimate \eqref{eq:order} with the square-root term in
\eqref{eq:single}. At levels $L<q\le2L$, the condition $q\mid I_p$
forces $h_p\le\beta X/L$ for $p\le\beta X$. The two bounds for
the sum of the counts have the same power of $X$ when
\[
 (X/L)^{3/2}=L\sqrt X
 \quad\Longleftrightarrow\quad X=L^{5/2}
 \quad\Longleftrightarrow\quad L=X^{2/5}.
\]
We now make the comparison at this scale, retaining the logarithmic
factors and the normalization in the projection.

Fix $0<\alpha<\beta$, let $L\to\infty$ and put $X=L^{5/2}$. Use
the notation of Section~\ref{sec:projections} with
\[
 \AAx=\{p>3:\alpha X<p\le\beta X\},\qquad
 n=\#\AAx,\qquad f(p)=I_p .
\]
Here all indices are retained. For $L<q\le2L$ and $p\in\AAx$,
we have $p>\alpha X>2L\ge q$ for large $L$, since
$\alpha X/(2L)=\tfrac12\alpha L^{3/2}\to\infty$. Thus
$\AAx_q=\AAx$, $n_q=n$, $\ep_q=0$ and $N_q=T_q(X;\alpha,\beta)$.
For any family $u_q$ on the block write
\[
 \av{u_q}=\frac{1}{\Pi(L)}\sum_{L<q\le2L}u_q,\qquad
 \Pi(L)=\pi(2L)-\pi(L).
\]

\room[10]
\begin{theorem}\label{th:test}
Unconditionally,
\begin{equation}\label{eq:mean}
 \av{\frac{N_q}{\sqrt X}}
 =\av{\frac{Y_q}{q\sqrt X}}+o(1)
 =\av{\frac{|Y_q|}{q\sqrt X}}+o(1)
 \ll_{\alpha,\beta}1 .
\end{equation}
All three means tend to zero if
\begin{equation}\label{eq:target}
 \sum_{L<q\le2L}\DD_q=o(XL^3/\log L).
\end{equation}
Under $\mathcal H_{2,\mathrm{pr}}$, vanishing of any of the three
means also implies \eqref{eq:target}. Moreover, the first mean in
\eqref{eq:mean} tends to zero for every $0<\alpha<\beta$ if and only if
\[
 \av{\frac{T_q(q^{5/2};\alpha,\beta)}{q^{5/4}}}\longrightarrow0
 \qquad\text{for every }0<\alpha<\beta .
\]
This last equivalence is unconditional.
\end{theorem}
\begin{proof}
\emph{Comparison at one level.}
Since $q\mid I_p$ implies $q\mid p-1$, and every $p$ counted by $P_q$
has the form $1+jq$ for an integer $j\ge1$, we have
\[
 0\le N_q\le P_q\le\left\lfloor\frac{\beta X-1}{q}\right\rfloor
 \le\frac{\beta X}{q},\qquad n\le\beta X.
\]
Subtracting $qN_q$ in \eqref{eq:scalar} and using $q/(q-1)\le3/2$,
we obtain
\begin{align*}
 Y_q-qN_q
 &=\left(\frac{q(q-2)}{q-1}-q\right)N_q-P_q+\frac{n}{q-1}\\
 &=-\frac{q}{q-1}N_q-P_q+\frac{n}{q-1},\\
 |Y_q-qN_q|
 &\le\frac32\frac{\beta X}{q}+\frac{\beta X}{q}
              +\frac32\frac{\beta X}{q}
 =\frac{4\beta X}{q}.
\end{align*}
Write $z_q=|Y_q|/(q\sqrt X)$. Because $N_q\ge0$, the reverse
triangle inequality gives
\[
 \left|z_q-\frac{N_q}{\sqrt X}\right|
 \le\left|\frac{Y_q}{q\sqrt X}-\frac{N_q}{\sqrt X}\right|
 \le\frac{4\beta\sqrt X}{q^2}
 \le4\beta X^{1/2-4/5}=4\beta X^{-3/10}.
\]
Averaging these inequalities bounds the difference of each of the
last two means in \eqref{eq:mean} from the first by $4\beta X^{-3/10}$.

\smallskip\noindent\emph{The unconditional first moment.}
For each $p\in\AAx$ let $r_L(p)$ be the number of distinct primes
$q\in(L,2L]$ dividing $I_p$. If $r_L(p)\ge1$, then $I_p>L$, so
$h_p=(p-1)/I_p<\beta X/L$. Three distinct such primes would give
\[
 \beta X>p-1\ge I_p\ge q_1q_2q_3>L^3=X^{6/5},
\]
which is impossible once $X^{1/5}>\beta$. Interchanging the two
finite sums gives
\begin{align*}
 \sum_{L<q\le2L}N_q
 &=\sum_{p\in\AAx}\sum_{L<q\le2L}\ind_{\{q\mid I_p\}}
   =\sum_{p\in\AAx}r_L(p)\\
 &\le 2\#\{p\in\AAx:h_p\le\beta X/L\}\\
 &\le\frac{2}{\log(\alpha X)}
         \sum_{\substack{p>3\\h_p\le\beta X/L}}\log p
 \ll_{\alpha,\beta}\frac{(X/L)^{3/2}}{\log X}.
\end{align*}
The last bound uses \eqref{eq:order} with $\beta X/L\ge1$ and
$\log(\alpha X)\ge\tfrac12\log X$. By the prime number theorem,
\[
 \Pi(L)=\frac{2L}{\log(2L)}-\frac{L}{\log L}
          +o(L/\log L)\sim\frac L{\log L}.
\]
Consequently
\[
 \av{\frac{N_q}{\sqrt X}}
 \ll_{\alpha,\beta}\frac{(X/L)^{3/2}}{L\sqrt X}
                \frac{\log L}{\log X}
 =\frac{X}{L^{5/2}}\frac{\log L}{\log X}
 \ll 1 .
\]
Indeed $X/L^{5/2}=1$ and $\log L/\log X=2/5$. This gives the
boundedness in \eqref{eq:mean} and completes the unconditional
comparison.

\smallskip\noindent\emph{From energy to a first moment and back.}
The definition $\DD_q=q|Y_q|^2/(q-2)$ gives the exact identity
\[
 \frac{1}{XL^2\Pi(L)}\sum_{L<q\le2L}\DD_q
 =\av{\frac{q^2}{L^2}\frac{q}{q-2}z_q^2}.
\]
Since $1\le q^2/L^2\le4$ and $1\le q/(q-2)\le3$, we have
\[
 \av{z_q^2}\le
 \frac{\sum_{L<q\le2L}\DD_q}{XL^2\Pi(L)}
 \le12\av{z_q^2},\qquad
 \frac{XL^2\Pi(L)}{XL^3/\log L}
 =\frac{\Pi(L)\log L}{L}\longrightarrow1.
\]
Hence \eqref{eq:target} is equivalent to $\av{z_q^2}\to0$.
Cauchy--Schwarz gives
\[
 0\le\av{z_q}^{\,2}
 =\frac{(\sum_{L<q\le2L}z_q)^2}{\Pi(L)^2}
 \le\frac{\Pi(L)\sum_{L<q\le2L}z_q^2}{\Pi(L)^2}
 =\av{z_q^2}.
\]
Thus \eqref{eq:target} forces $\av{z_q}\to0$ and then all three
means vanish by the pointwise comparison.

For the converse, assume $\mathcal H_{2,\mathrm{pr}}$. For large
$X$ each prime $q$ in the block satisfies $2\le q\le\beta X$.
Apply Lemma~\ref{lem:single} at $m=q$, using $\ph(q)=q-1$ and
$q(q-1)\ge q^2/2\ge X^{4/5}/2$. This gives
\[
 \frac{N_q}{\sqrt X}\ll_{\alpha,\beta}
 \frac{\sqrt X}{q(q-1)\log X}+1
 \le\frac{2X^{-3/10}}{\log X}+1.
\]
It follows that $0\le z_q\le N_q/\sqrt X+4\beta X^{-3/10}
\le C_{\alpha,\beta}$ for a constant independent of $q$ and $L$.
If any mean in \eqref{eq:mean} tends to zero, then $\av{z_q}\to0$
by the pointwise comparison. We obtain
\[
 0\le\av{z_q^2}\le C_{\alpha,\beta}\av{z_q}\longrightarrow0,
\]
which proves \eqref{eq:target}.

\smallskip\noindent\emph{Changing the prime interval with $q$.}
On the block $L<q\le2L$ we have
$X<q^{5/2}\le2^{5/2}X$ and
$\sqrt X<q^{5/4}\le2^{5/4}\sqrt X$. In particular,
\begin{align*}
 (\alpha q^{5/2},\beta q^{5/2}]&\subset(\alpha X,2^{5/2}\beta X],\\
 (\alpha X,\beta X]&\subset
        (2^{-5/2}\alpha q^{5/2},\beta q^{5/2}].
\end{align*}
In each inclusion the same condition $q\mid I_p$ is imposed on both
intervals. By nonnegativity and the bounds for $q^{5/4}$,
\begin{align*}
 0\le\av{\frac{T_q(q^{5/2};\alpha,\beta)}{q^{5/4}}}
 &\le\av{\frac{T_q(X;\alpha,2^{5/2}\beta)}{\sqrt X}},\\
 0\le\av{\frac{T_q(X;\alpha,\beta)}{\sqrt X}}
 &\le 2^{5/4}
      \av{\frac{T_q(q^{5/2};2^{-5/2}\alpha,\beta)}{q^{5/4}}}.
\end{align*}
Both adjusted pairs of endpoints are fixed and admissible. Applying
the assumed vanishing to the right side of the corresponding
inequality proves each direction.
\end{proof}

\section{The quarter moment of the rank-two index}\label{sec:endpoint}

Here we give a direct proof of the connection between the scalar
test and the moment of $I_p$. The analytic assumption in this
section is $\mathcal H_2$ at all integer levels.
The fields $J_m$ enter through fixed-level densities. We abbreviate
$T_m(X;1,2)$ to $T_m(X)$ and recall that $\Pi(X)=\pi(2X)-\pi(X)$.
For comparison, the distribution theorem in \cite[Theorem~1.1]{PM}
uses the joint division fields and yields convergence of moments
of orders below $1/4$ in rank two under GRH. Here the order $1/4$
itself will be characterized by a vanishing condition.

\subsection{The exact-index law}
We first identify the limiting masses, which determine the candidate
value of the moment. For positive integers $m$ put $w_m=1/[J_m:\QQ]$.
For $y\ge3$ define $\mathcal N_m(y)=\#\{3<p\le y:m\mid I_p\}$. Let $\mathcal G_m$
be the Galois group of $J_m/\QQ$. For $p\nmid 6m$,
Lemma~\ref{lem:split} identifies the condition $m\mid I_p$ with
Frobenius lying in the singleton conjugacy class $\{1\}\subset \mathcal G_m$.
The Chebotarev density theorem in this fixed extension therefore gives
\[
 \mathcal N_m(y)=\frac{|\{1\}|}{|\mathcal G_m|}\pi(y)+o_m(\pi(y))
       =w_m\pi(y)+o_m(\pi(y)).
\]
The finitely many primes dividing $6m$ affect this count by $O_m(1)$.
Write $\epsilon_m(y)=\mathcal N_m(y)-w_m\pi(y)$. The prime number theorem gives
$\pi(X)/\Pi(X)\to1$ and $\pi(2X)/\Pi(X)\to2$. Hence
\[
 \frac{T_m(X)}{\Pi(X)}
 =\frac{\mathcal N_m(2X)-\mathcal N_m(X)}{\Pi(X)}
 = w_m+\frac{\epsilon_m(2X)-\epsilon_m(X)}{\Pi(X)}
 \longrightarrow w_m .
\]
For use when $m$ varies, the inclusion $K_m\subseteq J_m$ and the
degree estimate proved in Lemma~\ref{lem:single} give
\[
 [J_m:\QQ]=[J_m:K_m][K_m:\QQ]\ge \tfrac12 m\ph(m),
 \qquad 0<w_m\le\frac{2}{m\ph(m)}.
\]
For $m=1$ these inequalities follow from $J_1=\QQ$.

The next bound controls the sum of the degree estimates over
integer levels, both for the counting law and for the weighted moment.

\begin{lemma}\label{lem:totient}
For $U\ge1$ and fixed $0\le s<1$,
\begin{equation}\label{eq:totient}
 \sum_{m>U}\frac{m^s}{m\ph(m)}\ll_s U^{s-1}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mu$ be the M\"obius function, with $\mu(1)=1$, $\mu(d)=0$ if
$d$ has a squared prime factor, and $\mu(d)=(-1)^j$ if $d$ is a product
of $j$ distinct primes. Here products indexed by $\ell$ run over primes.
Expanding over the distinct primes $\ell\mid m$
gives
\[
 \frac{m}{\ph(m)}
 =\prod_{\ell\mid m}\frac{\ell}{\ell-1}
 =\prod_{\ell\mid m}\left(1+\frac1{\ell-1}\right)
 =\sum_{d\mid m}\frac{\mu(d)^2}{\ph(d)}.
\]
In fact, each subset of those primes gives a squarefree divisor $d$
and contributes $\prod_{\ell\mid d}(\ell-1)^{-1}=1/\ph(d)$.
Since $\ph(d)\ge\sqrt{d/2}$ by Proposition~\ref{prop:collision},
the constant $C_0=\sum_{d\ge1}1/(d\ph(d))$ satisfies
$C_0\le\sqrt2\sum_{d\ge1}d^{-3/2}<\infty$. For $V\ge1$, interchanging
the two finite sums gives
\[
 \sum_{m\le V}\frac{m}{\ph(m)}
 =\sum_{d\le V}\frac{\mu(d)^2}{\ph(d)}\sum_{a\le V/d}1
 =\sum_{d\le V}\frac{\mu(d)^2}{\ph(d)}
     \left\lfloor\frac Vd\right\rfloor
 \le C_0 V .
\]
For $j\ge0$ put $V_j=2^j U$. Since $s-2<0$,
\[
 \sum_{V_j<m\le2V_j}\frac{m^s}{m\ph(m)}
 =\sum_{V_j<m\le2V_j}m^{s-2}\frac{m}{\ph(m)}
 \le V_j^{s-2}\sum_{m\le2V_j}\frac{m}{\ph(m)}
 \le 2C_0 V_j^{s-1}.
\]
These disjoint blocks cover every integer $m>U$, and $2^{s-1}<1$.
Their combined bound is
$2C_0 U^{s-1}\sum_{j\ge0}2^{j(s-1)}=2C_0 U^{s-1}/(1-2^{s-1})$.
\end{proof}

We now pass from divisibility probabilities $w_m$ to exact-index
probabilities by finite inclusion and exclusion. A uniform tail
estimate will justify removing the finite truncation.

\begin{prop}\label{prop:law}
Assume $\mathcal H_2$. For each positive integer $k$, the limiting
frequency of $I_p=k$ exists, both up to $X$ and in $(X,2X]$, and is
\[
 \delta_k=\sum_{j\ge1}\mu(j)w_{kj}.
\]
These numbers sum to one, and $\mathfrak M_{1/4}=\sum_{k\ge1}k^{1/4}\delta_k$ is finite.
\end{prop}
\begin{proof}
\emph{A bound uniform in the truncation.}
For $X\ge3$ with $\Pi(X)>0$ and $K\ge2$, put
\[
 \nu_X^{\rm dy}(k)=
 \frac{\#\{X<p\le2X:I_p=k\}}{\Pi(X)},\qquad
 \mathcal F_X(K)=\frac{\#\{X<p\le2X:I_p>K\}}{\Pi(X)} .
\]
First take $X$ large enough that $K<X^{2/5}$. Each prime with
$I_p=m$ contributes to $T_m(X)$, since $m\mid I_p$. Applying
\eqref{eq:single} with $(\alpha,\beta)=(1,2)$ and then
\eqref{eq:totient} with $s=0$ gives
\begin{align*}
 \#\{X<p\le2X:K<I_p\le X^{2/5}\}
 &\le\sum_{K<m\le X^{2/5}}T_m(X)\\
 &\ll\frac{X}{\log X}\sum_{m>K}\frac1{m\ph(m)}
             +X^{2/5}\sqrt X\\
 &\ll\frac{X}{K\log X}+X^{9/10}.
\end{align*}
If $I_p>X^{2/5}$ then $h_p=(p-1)/I_p<2X^{3/5}$. As $\log p\ge\log X$
on the interval, \eqref{eq:order} implies
\begin{align*}
 (\log X)\#\{X<p\le2X:I_p>X^{2/5}\}
 &\le\sum_{\substack{p>3\\h_p\le2X^{3/5}}}\log p\\
 &\ll (2X^{3/5})^{3/2}\ll X^{9/10}.
\end{align*}
Division by $\Pi(X)\sim X/\log X$ gives
$\mathcal F_X(K)\ll K^{-1}+X^{-1/10}\log X+X^{-1/10}$ with an absolute
constant. In particular,
\begin{equation}\label{eq:masstail}
 \limsup_{X\to\infty} \mathcal F_X(K)\ll K^{-1}.
\end{equation}

\smallskip\noindent\emph{Finite inclusion and exclusion.}
Fix $k$ and $B\ge2$. Write $\mathcal P(B)=\prod_{\ell\le B,\ \ell\ {\rm prime}}\ell$
and define
\[
 \xi_{k,B}(p)=\sum_{j\mid \mathcal P(B)}\mu(j)\ind_{\{kj\mid I_p\}} .
\]
When $k\nmid I_p$, every summand vanishes. Otherwise set $a=I_p/k$.
The sum then runs over divisors of $\gcd(a,\mathcal P(B))$ and equals
\[
 \sum_{j\mid\gcd(a,\mathcal P(B))}\mu(j)
 =\prod_{\ell\mid\gcd(a,\mathcal P(B))}(1-1)
 =\ind_{\{\gcd(a,\mathcal P(B))=1\}},
\]
with the empty product equal to one. If $a=1$ this indicator is one.
If $a>1$ and the indicator is one, any prime divisor of $a$ exceeds
$B$, so $I_p=ka>kB$. We obtain the pointwise bounds
\[
 0\le\xi_{k,B}(p)-\ind_{\{I_p=k\}}\le\ind_{\{I_p>kB\}}.
\]
Averaging over $X<p\le2X$ yields
\[
 0\le \sum_{j\mid \mathcal P(B)}\mu(j)\frac{T_{kj}(X)}{\Pi(X)}
          -\nu_X^{\rm dy}(k)
 \le \mathcal F_X(kB) .
\]
For fixed $B$ every $kj$ in this sum is fixed. Thus the divisibility
limits above and \eqref{eq:masstail} give
\[
 \limsup_{X\to\infty}
 \left|\nu_X^{\rm dy}(k)-\sum_{j\mid \mathcal P(B)}\mu(j)w_{kj}\right|
 \ll (kB)^{-1}.
\]

\smallskip\noindent\emph{Removing the truncation.}
The multiples $kj$ form a subset of the positive integers. Using the
degree bound and the constant $C_0$ in the proof of
Lemma~\ref{lem:totient}, we obtain absolute convergence from
\[
 \sum_{j\ge1}|\mu(j)|w_{kj}
 \le \sum_{j\ge1}\frac{2}{kj\ph(kj)}
 \le 2\sum_{m\ge1}\frac1{m\ph(m)}=2C_0<\infty .
\]
Every squarefree $j\le B$ divides $\mathcal P(B)$. The remaining error satisfies
\[
 \left|\sum_{j\ge1}\mu(j)w_{kj}
       -\sum_{j\mid \mathcal P(B)}\mu(j)w_{kj}\right|
 \le\sum_{j>B}w_{kj}
 \le 2\sum_{m>kB}\frac1{m\ph(m)}
 \ll\frac1{kB}.
\]
The triangle inequality therefore gives
\[
 \limsup_{X\to\infty}|\nu_X^{\rm dy}(k)-\delta_k|
 \ll \frac{1}{kB}+\frac{1}{kB}.
\]
Letting $B$ grow with $k$ fixed proves convergence at that $k$. For fixed $K$ we can now take a limit in the finite sum
\[
 0\le 1-\sum_{k\le K}\delta_k
   =\lim_{X\to\infty}\left(1-\sum_{k\le K}\nu_X^{\rm dy}(k)\right)
   =\lim_{X\to\infty}\mathcal F_X(K)\ll K^{-1}.
\]
Letting $K\to\infty$ proves that the masses sum to one. Moreover,
$\nu_X^{\rm dy}(k)\le T_k(X)/\Pi(X)$, so
\[
 0\le\delta_k\le w_k\le\frac{2}{k\ph(k)}\le2\sqrt2\,k^{-3/2},
 \qquad
 \sum_{k\ge1}k^{1/4}\delta_k\le2\sqrt2\sum_{k\ge1}k^{-5/4}<\infty .
\]

\smallskip\noindent\emph{Transfer to all primes up to $X$.}
Write $A_k(y)=\#\{3<p\le y:I_p=k\}$. Given $\epsilon>0$, choose
$Y_0\ge3$ so that for every $Y\ge Y_0$,
\[
 |A_k(2Y)-A_k(Y)-\delta_k\Pi(Y)|
   =\Pi(Y)|\nu_Y^{\rm dy}(k)-\delta_k|\le\epsilon\Pi(Y).
\]
For $X\ge2Y_0$ put $Y_j=X/2^{j+1}$, and take $J$ maximal with
$Y_J\ge Y_0$. Then $Y_J<2Y_0$. The intervals $(Y_j,2Y_j]$,
$0\le j\le J$, partition $(Y_J,X]$. Telescoping both counts yields
\begin{align*}
 |A_k(X)-\delta_k\pi(X)|
 &\le\sum_{j=0}^J\epsilon\Pi(Y_j)+|A_k(Y_J)-\delta_k\pi(Y_J)|\\
 &\le\epsilon\big(\pi(X)-\pi(Y_J)\big)+\pi(2Y_0).
\end{align*}
Divide by $\pi(X)$, take the limit superior as $X\to\infty$, and
then let $\epsilon\to0$.
\end{proof}

\subsection{Translating between prime windows}
The scalar test fixes a block of moduli $q\in(L,2L]$ and counts
primes $p$ near $X=L^{5/2}$. For the moment we instead fix a dyadic
interval of primes $p$ and sum over a window of moduli. The next lemma
translates between these two choices, including the normalization.

For $Y\ge3$, put $A_Y=Y^{2/5}$ and, for fixed $0<c<C$, define
\[
 \mathcal V_{c,C}(Y)=\frac{\log Y}{Y^{9/10}}
             \sum_{cA_Y<q\le CA_Y}T_q(Y).
\]

\begin{lemma}\label{lem:windows}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt]
\item For every $0<\alpha<\beta$, one has
$\langle T_q(X;\alpha,\beta)/\sqrt X\rangle_L\to0$ with
$X=L^{5/2}$ and $L$ real tending to infinity.
\item The same assertion holds for $L=2^j$ as $j\to\infty$ through integers.
\item For every fixed $0<c<C$, $\mathcal V_{c,C}(Y)\to0$ as $Y\to\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
For fixed $\alpha,\beta$ define
$B(L;\alpha,\beta)=\sum_{L<q\le2L}T_q(L^{5/2};\alpha,\beta)$.
With $X=L^{5/2}$ the expression in (a) is
\[
 \av{\frac{T_q(X;\alpha,\beta)}{\sqrt X}}
 =\frac{B(L;\alpha,\beta)}{\Pi(L)\sqrt X}.
\]
Since $L=X^{2/5}$ and $\log L=(2/5)\log X$, the prime number theorem
gives
\[
 \Pi(L)\sqrt X\sim\frac{L\sqrt X}{\log L}
   =\frac52\,\frac{X^{9/10}}{\log X}.
\]
Thus the vanishing of the mean is equivalent to
$B(L;\alpha,\beta)=o(X^{9/10}/\log X)$, also along a subsequence.
In particular, (a) implies (b).

\smallskip\noindent\emph{From (b) to (c).}
Fix $0<c<C$. Let $\mathcal L_Y$ consist of all powers of two $L$
for which $(L,2L]$ meets $(cA_Y,CA_Y]$. Each satisfies
$cA_Y/2<L<CA_Y$. Comparing the largest and smallest powers of two
therefore gives
\[
 \#\mathcal L_Y\le 2+\left\lceil\frac{\log(C/c)}{\log2}\right\rceil .
\]
For $L\in\mathcal L_Y$ put $X_L=L^{5/2}$. Raising the bounds on $L$
to the power $5/2$ and using $A_Y^{5/2}=Y$ gives
\[
 (c/2)^{5/2}Y<X_L<C^{5/2}Y,\qquad
 C^{-5/2}X_L\le Y<2Y\le 2(2/c)^{5/2}X_L .
\]
Thus $\alpha_0=C^{-5/2}$ and $\beta_0=2(2/c)^{5/2}$ work for
every block in the cover. Each prime counted by $T_q(Y)$ lies in
$(\alpha_0 X_L,\beta_0 X_L]$ for the block containing $q$. Extending
each partial block to the entire block gives
\begin{align*}
 0\le \mathcal V_{c,C}(Y)
 &\le \frac{\log Y}{Y^{9/10}}\sum_{L\in\mathcal L_Y}B(L;\alpha_0,\beta_0)\\
 &=\sum_{L\in\mathcal L_Y}
   \left(\frac{X_L}{Y}\right)^{9/10}\frac{\log Y}{\log X_L}
   \frac{B(L;\alpha_0,\beta_0)\log X_L}{X_L^{9/10}} .
\end{align*}
The first two factors are bounded in terms of $c,C$. By (b), the
last factor tends to zero uniformly over this set of powers of two. Given $\epsilon>0$ the bound $\epsilon$ holds for every dyadic $L$
above some $L_0$, and $cA_Y/2>L_0$ eventually. The number of summands
is bounded, proving (c).

\smallskip\noindent\emph{From (c) to (a).}
Fix $0<\alpha<\beta$ and now take arbitrary large real $L$. Put
$J=\lceil\log(\beta/\alpha)/\log2\rceil$. For $0\le j<J$ set
$s_j=2^j\alpha$ and $Y_j=s_jX$. Then
\[
 (\alpha X,\beta X]\subseteq\bigcup_{j=0}^{J-1}(Y_j,2Y_j],
 \qquad
 A_{Y_j}=s_j^{2/5}L .
\]
Set $c_j=s_j^{-2/5}$ and $C_j=2s_j^{-2/5}$, so that
$(L,2L]=(c_j A_{Y_j},C_j A_{Y_j}]$. Since all counts are nonnegative,
\begin{align*}
 B(L;\alpha,\beta)&\le\sum_{j=0}^{J-1}\sum_{L<q\le2L}T_q(Y_j)
  =\sum_{j=0}^{J-1}\frac{Y_j^{9/10}}{\log Y_j}\,
                 \mathcal V_{c_j,C_j}(Y_j),\\
 \frac{B(L;\alpha,\beta)\log X}{X^{9/10}}
 &\le\sum_{j=0}^{J-1}s_j^{9/10}
      \frac{\log X}{\log X+\log s_j}\,\mathcal V_{c_j,C_j}(s_jX).
\end{align*}
Each $s_j,c_j,C_j$ is fixed, so each logarithmic ratio tends to one
and each window term tends to zero by (c). Taking the limit in the
finite sum gives (a) by the normalization at the start of the proof.
\end{proof}

\subsection{Uniform control of the weighted tail}
The exact-index law controls every fixed truncation of $I_p^{1/4}$.
The critical window can obstruct convergence only through large
indices. We estimate the omitted weighted mass in both directions.

For integers $K\ge2$ define
\[
 \mathcal T_K(Y)=\frac{\log Y}{Y}
          \sum_{\substack{Y<p\le2Y\\I_p>K}}I_p^{1/4}.
\]
Here and below $Y$ is large enough that all primes in the interval
exceed $3$.

\begin{lemma}\label{lem:weighted}
For fixed $0<c<C$ and $K$, all sufficiently large $Y$ satisfy
\[
 \mathcal V_{c,C}(Y)\le 2c^{-1/4}\mathcal T_K(Y).
\]
Assume $\mathcal H_2$. For fixed $H>2$, $K\ge2$ and sufficiently
large $Y$ depending on $K,H$, one has, with an absolute implied constant,
\begin{align}
 \mathcal T_K(Y)\ll{}& K^{-3/4}+H^{-5/4}+H^{-3/4}
       +H^{1/4}\mathcal V_{1/H,H}(Y) \notag\\[-2pt]
 &\quad+H^{1/4}Y^{-1/25}\log Y .\label{eq:weighted}
\end{align}
\end{lemma}
\begin{proof}
\emph{Counting the divisors in the window.}
Write $\omega_{c,C}(p;Y)$ for the number of distinct prime divisors
of $I_p$ in $(cA_Y,CA_Y]$. Interchanging the order of summation gives
\[
 \sum_{cA_Y<q\le CA_Y}T_q(Y)
 =\sum_{Y<p\le2Y}\ \sum_{\substack{cA_Y<q\le CA_Y\\q\mid I_p}}1
 =\sum_{Y<p\le2Y}\omega_{c,C}(p;Y).
\]
If $\omega_{c,C}(p;Y)\ge3$, three distinct prime divisors would give
$2Y>I_p\ge q_1q_2q_3>(cA_Y)^3=c^3Y^{6/5}$. For fixed $c>0$
this is impossible once $c^3Y^{1/5}>2$. Also
$\omega_{c,C}(p;Y)>0$ implies $I_p>cA_Y$. For $cA_Y>K$ we obtain
\[
 \omega_{c,C}(p;Y)
 \le 2\ind_{\{I_p>cA_Y\}}
 \le 2(cA_Y)^{-1/4} I_p^{1/4}\ind_{\{I_p>K\}} .
\]
Summing the pointwise inequality and using $A_Y=Y^{2/5}$ gives
\begin{align*}
 \mathcal V_{c,C}(Y)
 &\le 2c^{-1/4}A_Y^{-1/4}
       \frac{\log Y}{Y^{9/10}}
       \sum_{\substack{Y<p\le2Y\\I_p>K}} I_p^{1/4}\\
 &=2c^{-1/4}Y^{1-9/10-(2/5)(1/4)}\mathcal T_K(Y)
 =2c^{-1/4}\mathcal T_K(Y).
\end{align*}
This direction is unconditional.

For the second bound assume $\mathcal H_2$. Put $U_Y=Y^{9/25}$.
Since $A_Y/U_Y=Y^{1/25}$, we can take $Y$ large enough that
\[
 K<U_Y<A_Y/H<HA_Y<2Y,\qquad
 \log(A_Y/H)=\tfrac25\log Y-\log H\ge\tfrac15\log Y .
\]
All implied constants below are absolute. For $0<a<b$ denote the
unnormalized weighted sum by
\[
 \mathcal W_Y(a,b)=\sum_{\substack{Y<p\le2Y\\ a<I_p\le b}}I_p^{1/4}.
\]
As $I_p\le p-1<2Y$, the decomposition into three ranges is exact.
\[
 \mathcal T_K(Y)=\frac{\log Y}{Y}
 \big(\mathcal W_Y(K,U_Y)+\mathcal W_Y(U_Y,HA_Y)+\mathcal W_Y(HA_Y,2Y)\big).
\]

\smallskip\noindent\emph{Indices between $K$ and $U_Y$.}
Grouping by the exact index, then bounding the count at $m$ by the
number of indices divisible by $m$, we find
\begin{align*}
 \mathcal W_Y(K,U_Y)
 &=\sum_{K<m\le U_Y}m^{1/4}\#\{Y<p\le2Y:I_p=m\}\\
 &\le\sum_{K<m\le U_Y}m^{1/4}T_m(Y)\\
 &\ll \frac{Y}{\log Y}\sum_{m>K}\frac{m^{1/4}}{m\ph(m)}
             +\sqrt Y\sum_{m\le U_Y}m^{1/4}.
\end{align*}
We used \eqref{eq:single} for $2\le m\le U_Y<2Y$.
Lemma~\ref{lem:totient} with $s=1/4$ bounds the first sum by
$O(K^{-3/4})$. The second sum is at most $U_Y\cdot U_Y^{1/4}$,
so its contribution before normalization is at most
$\sqrt Y\,U_Y^{5/4}=Y^{1/2+(9/25)(5/4)}=Y^{19/20}$. Therefore
\[
 \frac{\log Y}{Y}\mathcal W_Y(K,U_Y)\ll K^{-3/4}+Y^{-1/20}\log Y .
\]

\smallskip\noindent\emph{Indices larger than $HA_Y$.}
For $HA_Y\le D<2Y$, each prime in $\mathcal W_Y(D,2D)$ satisfies
$h_p=(p-1)/I_p<2Y/D$. Using \eqref{eq:order} and the maximal weight
on this block gives
\begin{align*}
 \mathcal W_Y(D,2D)
 &\le \frac{(2D)^{1/4}}{\log Y}
          \sum_{\substack{p>3\\ h_p\le 2Y/D}}\log p\\
 &\ll \frac{D^{1/4}}{\log Y}\left(\frac YD\right)^{3/2}
   =\frac{Y^{3/2}}{D^{5/4}\log Y}.
\end{align*}
Set $D=2^jHA_Y$. The blocks meeting $(HA_Y,2Y]$ have $D<2Y$.
Extending the sum of upper bounds to all $j\ge0$ yields
\[
 \frac{\log Y}{Y}\mathcal W_Y(HA_Y,2Y)
 \ll \frac{Y^{1/2}}{(HA_Y)^{5/4}}\sum_{j\ge0}2^{-5j/4}
 =\frac{H^{-5/4}}{1-2^{-5/4}},
\]
because $A_Y^{5/4}=Y^{1/2}$.

\smallskip\noindent\emph{Indices between $U_Y$ and $HA_Y$.}
In this range every weight is at most
$(HA_Y)^{1/4}=H^{1/4}Y^{1/10}$. To count the primes, first suppose
all prime factors of $I_p$ are at most $U_Y$. If one factor belongs
to $[\sqrt{U_Y},U_Y]$, take it as $m$. Otherwise write
$I_p=r_1\cdots r_a$ with each $r_i<\sqrt{U_Y}$, listing factors with
multiplicity. Since $I_p>U_Y$, there is a least $j$ with
$\prod_{i=1}^j r_i\ge\sqrt{U_Y}$. The divisor $m=\prod_{i=1}^j r_i$
satisfies
\[
 \sqrt{U_Y}\le m=\left(\prod_{i=1}^{j-1}r_i\right)r_j
 <\sqrt{U_Y}\sqrt{U_Y}=U_Y .
\]
If instead a prime factor exceeds $U_Y$, it lies in $(U_Y,A_Y/H]$
or $(A_Y/H,HA_Y]$, since every divisor of $I_p$ is at most $HA_Y$.
Define the three upper counts
\[
 C_1=\sum_{\sqrt{U_Y}\le m\le U_Y}T_m(Y),\qquad
 C_2=\sum_{U_Y<q\le A_Y/H}T_q(Y),\qquad
 C_3=\sum_{A_Y/H<q\le HA_Y}T_q(Y).
\]
Every prime in this middle range is counted at least once. Hence
\[
 \frac{\log Y}{Y}\mathcal W_Y(U_Y,HA_Y)
 \le H^{1/4}\frac{\log Y}{Y^{9/10}}(C_1+C_2+C_3).
\]

For $C_1$ use \eqref{eq:single}, then \eqref{eq:totient} at $s=0$
with lower cutoff $\sqrt{U_Y}/2$ to include a possible integer at
$\sqrt{U_Y}$. We get
\begin{align*}
 C_1
 &\ll \frac{Y}{\log Y}\sum_{m>\sqrt{U_Y}/2}\frac1{m\ph(m)}
                 +\sqrt Y\,U_Y\\
 &\ll \frac{Y^{1-9/50}}{\log Y}+Y^{1/2+9/25}
  =\frac{Y^{41/50}}{\log Y}+Y^{43/50}.
\end{align*}
For $q>U_Y$ the prime-level degree factor satisfies
$q\ph(q)=q(q-1)\ge q^2/2>Y^{18/25}/2$. Thus on the range of $C_2$,
\[
 T_q(Y)\ll\frac{Y^{1-18/25}}{\log Y}+\sqrt Y\ll\sqrt Y .
\]
The prime number theorem and the lower bound on $\log(A_Y/H)$ give
\[
 C_2\ll\sqrt Y\,\pi(A_Y/H)
 \ll\frac{\sqrt Y\,A_Y}{H\log(A_Y/H)}
 \ll\frac{Y^{9/10}}{H\log Y}.
\]
Finally $C_3=Y^{9/10}\mathcal V_{1/H,H}(Y)/\log Y$ by definition.
Since $9/10=45/50$, substitution in the estimate for the middle range
gives
\begin{align*}
 \frac{\log Y}{Y}\mathcal W_Y(U_Y,HA_Y)
 &\ll H^{1/4}\left(Y^{-2/25}+Y^{-1/25}\log Y\right)\\
 &\quad +H^{-3/4}+H^{1/4}\mathcal V_{1/H,H}(Y).
\end{align*}
Adding the bounds for all three ranges now yields \eqref{eq:weighted}.
Indeed, for $Y\ge e$ and $H>2$ the two smaller errors satisfy
$Y^{-1/20}\log Y+H^{1/4}Y^{-2/25}
\le 2H^{1/4}Y^{-1/25}\log Y$.
\end{proof}

\subsection{Equivalence with the scalar test}
We can now identify precisely what the scalar test would have to
prove at the endpoint. The assumption here concerns the fields $K_m$
at all integer levels. The proof uses truncation to pass from the law in
Proposition~\ref{prop:law} to a weighted limit.

\begin{theorem}\label{th:endpoint}
Under $\mathcal H_2$ the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt]
 \item $\displaystyle
 \frac1{\pi(y)}\sum_{3<p\le y}I_p^{1/4}\longrightarrow\mathfrak M_{1/4}$,
 where $\mathfrak M_{1/4}$ is the convergent series in Proposition~\ref{prop:law}.
 \item For every $0<\alpha<\beta$, one has
 $\displaystyle\av{N_q/\sqrt X}\to0$ on the blocks of
 Section~\ref{sec:splitting}, with $X=L^{5/2}$ and $N_q=T_q(X;\alpha,\beta)$.
 \item For every such $\alpha,\beta$, the scalar energy satisfies \eqref{eq:target}.
\end{enumerate}
It suffices in \textup{(ii)} or \textup{(iii)} to use $L=2^j$ with
$j\to\infty$ through integers.
\end{theorem}
\begin{proof}
\emph{Truncation of the quarter moment.}
We first show that (i) is equivalent to the condition
\begin{equation}\label{eq:ui}
 \lim_{K\to\infty}\limsup_{Y\to\infty}\mathcal T_K(Y)=0 .
\end{equation}
Write $S(y)=\sum_{3<p\le y}I_p^{1/4}$. For $Y\ge3$ use the dyadic
means
\[
 M(Y)=\frac{S(2Y)-S(Y)}{\Pi(Y)},\qquad
 \overline M_K(Y)=\frac1{\Pi(Y)}\sum_{\substack{Y<p\le2Y\\I_p\le K}}I_p^{1/4}.
\]
For fixed $K$, grouping the truncated sum by the exact index and
using Proposition~\ref{prop:law} gives
\[
 \overline M_K(Y)=\sum_{k\le K}k^{1/4}
        \frac{\#\{Y<p\le2Y:I_p=k\}}{\Pi(Y)}
 \longrightarrow \mathfrak M_{1/4}(K)
 :=\sum_{k\le K}k^{1/4}\delta_k .
\]
The normalized tail and the difference of the means satisfy
\[
 \mathcal T_K(Y)=\frac{\Pi(Y)\log Y}{Y}\big(M(Y)-\overline M_K(Y)\big),
 \qquad \frac{\Pi(Y)\log Y}{Y}\longrightarrow 1 .
\]

Suppose (i) holds and set
$\eta(y)=S(y)/\pi(y)-\mathfrak M_{1/4}$. Then $\eta(y)\to0$ and
\[
 M(Y)-\mathfrak M_{1/4}
 =\frac{\pi(2Y)}{\Pi(Y)}\eta(2Y)
  -\frac{\pi(Y)}{\Pi(Y)}\eta(Y)\longrightarrow0,
\]
since the two ratios tend to $2$ and $1$, respectively. For fixed $K$
it follows that
$\lim_{Y\to\infty}\mathcal T_K(Y)
 =\mathfrak M_{1/4}-\mathfrak M_{1/4}(K)$.
The series in Proposition~\ref{prop:law} converges, so letting $K$
tend to infinity proves \eqref{eq:ui}.

Conversely, assume \eqref{eq:ui}. Nonnegativity and the relation
between the means give, for each $K$,
\begin{align*}
 \mathfrak M_{1/4}(K)
 &\le \liminf_{Y\to\infty}M(Y)\le\limsup_{Y\to\infty}M(Y)\\
 &\le \mathfrak M_{1/4}(K)+\limsup_{Y\to\infty}\mathcal T_K(Y).
\end{align*}
Letting $K\to\infty$ proves $M(Y)\to\mathfrak M_{1/4}$. To recover
the mean over all primes, fix $\epsilon>0$ and choose $Y_0\ge3$ such
that $|M(Y)-\mathfrak M_{1/4}|\le\epsilon$ for $Y\ge Y_0$. For
$y\ge2Y_0$ put $Y_j=y/2^{j+1}$ and let $J$ be the last index with
$Y_J\ge Y_0$. Since $Y_J<2Y_0$, telescoping gives
\begin{align*}
 \big|S(y)-\mathfrak M_{1/4}\pi(y)\big|
 &\le\sum_{j=0}^J\Pi(Y_j)\big|M(Y_j)-\mathfrak M_{1/4}\big|\\
 &\quad +\big|S(Y_J)-\mathfrak M_{1/4}\pi(Y_J)\big|\\
 &\le \epsilon\pi(y)+S(2Y_0)+\mathfrak M_{1/4}\pi(2Y_0).
\end{align*}
For fixed $\epsilon$ the last two terms are independent of $y$.
Division by $\pi(y)$, followed by $y\to\infty$ and $\epsilon\to0$,
proves (i).

\smallskip\noindent\emph{Passage from the tail to the scalar condition.}
Assuming \eqref{eq:ui}, fix $0<c<C$. For each fixed $K$, the first
bound of Lemma~\ref{lem:weighted} implies
\[
 0\le\limsup_{Y\to\infty}\mathcal V_{c,C}(Y)
 \le 2c^{-1/4}\limsup_{Y\to\infty}\mathcal T_K(Y).
\]
Sending $K$ to infinity gives $\mathcal V_{c,C}(Y)\to0$.
For the reverse implication assume this convergence for every fixed
pair $c,C$. Choose $K\ge2$ and $H>2$ and keep both fixed as $Y$ grows.
Then
\[
 H^{1/4}\mathcal V_{1/H,H}(Y)\longrightarrow0,\qquad
 H^{1/4}Y^{-1/25}\log Y\longrightarrow0.
\]
By \eqref{eq:weighted} there is an absolute constant $C_*$ with
\[
 0\le\limsup_{Y\to\infty}\mathcal T_K(Y)
 \le C_*\left(K^{-3/4}+H^{-5/4}+H^{-3/4}\right).
\]
The left side is independent of $H$. Letting $H\to\infty$ reduces
the upper bound to $C_*K^{-3/4}$, which tends to zero as $K\to\infty$.
This proves \eqref{eq:ui}.

Lemma~\ref{lem:windows} identifies the condition on $\mathcal V_{c,C}$
with (ii), both for real $L$ and for dyadic $L$ alone. Since
$\mathcal H_2$ includes $\mathcal H_{2,\mathrm{pr}}$, both directions of
Theorem~\ref{th:test} apply. In the present notation they give
\[
 \av{N_q/\sqrt X}\to0
 \quad\Longleftrightarrow\quad
 \frac{\log L}{XL^3}\sum_{L<q\le2L}\DD_q\to0 .
\]
The blockwise comparisons used there hold for every sufficiently large
$L$, and so remain valid on the subsequence $L=2^j$. This proves
the equivalence of (ii) and (iii) and the final assertion.
\end{proof}

\section{Conclusion}
The estimate \eqref{eq:mn} already fails on the last dyadic block
at $Q=x^{1/3}$ by Proposition~\ref{prop:short}. Allowing intermediate
prime divisors of $f(p)$ to contribute through the orthogonal
projection $\DD_q$ gives the larger exponents in
Theorem~\ref{th:main}. Both arguments apply to the actual indices
with the prescribed cutoff. The character identity
\eqref{eq:character} explains why the full two-frequency estimate
asks for more cancellation than the character bound requires.

For the group generated by $2$ and $3$, Theorem~\ref{th:rank} gives
a lower bound for the full energy over a range of levels. The
remaining question in Theorem~\ref{th:endpoint} concerns only
$\DD_q$ on a single block, for primes in a fixed relative interval.
The decay in \eqref{eq:target} for that group remains open here.

\room[9]
\section*{Code and reproducibility}
The accompanying software, \emph{Lower bounds for a two-frequency
sieve on shifted primes: finite computations for the index of 2}
(version 1.0.0, Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25143473}{\nolinkurl{10.5281/zenodo.25143473}}), reproduces the table in Section~\ref{sec:data}.
Running \texttt{python3 verify.py} checks both calculations of the
indices and compares the exact rational results with the supplied
data. The program uses only the Python standard library. All theorems
are proved independently of the numerical table.

\section*{Use of artificial intelligence}
OpenAI ChatGPT and Codex were used to develop and check arguments,
review the literature, draft and revise the manuscript, and prepare
and test the reproducibility software.


\begin{thebibliography}{9}
\bibitem{MN}
M.~Ram Murty and S.~Naik,
\href{https://arxiv.org/abs/2608.21573v1}{\emph{A non-abelian large sieve and Artin's primitive root conjecture}},
preprint, version~1 (21 August 2026).

\bibitem{KP}
P.~Kurlberg and C.~Pomerance,
\href{https://doi.org/10.4064/aa119-2-2}{\emph{On the periods of the linear congruential and power generators}},
Acta Arith. \textbf{119} (2005), 149--169.

\bibitem{BH}
R.~C.~Baker and G.~Harman,
\href{https://doi.org/10.4064/aa-83-4-331-361}{\emph{Shifted primes without large prime factors}},
Acta Arith. \textbf{83} (1998), 331--361.

\bibitem{Ford}
K.~Ford,
\href{https://ford126.web.illinois.edu/sieve2023.pdf}{\emph{Sieve methods}},
lecture notes, University of Illinois Urbana-Champaign, Spring 2023.

\bibitem{Hooley}
C.~Hooley, \href{https://doi.org/10.1515/crll.1967.225.209}{\emph{On Artin's conjecture}},
J. Reine Angew. Math. \textbf{225} (1967), 209--220.

\bibitem{GM}
L.~Greni\'e and G.~Molteni,
\href{https://doi.org/10.1090/mcom3039}{\emph{Explicit smoothed prime ideals theorems under GRH}},
Math. Comp. \textbf{85} (2016), 1875--1899.

\bibitem{PM}
S.~Pineda Montoya, \emph{Residual indices of fixed multiplicative
subgroups over number fields: power savings and moment obstructions},
\href{https://hexagonmath.org/pdf/2611.01069v1}{Hexagon 2611.01069v1}
(2026).
\end{thebibliography}
\end{document}